\documentclass[final,3p,times]{elsarticle}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{url}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{mathtools}
\usepackage{caption}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{float}
\usepackage{algorithm}
\usepackage{algpseudocode}
\makeatletter
\providecommand{\theHALG@line}{}
\renewcommand{\theHALG@line}{\thealgorithm.\arabic{ALG@line}}
\makeatother

\theoremstyle{plain}
\newtheorem{Theorem}{Theorem}[section]
\newtheorem{Lemma}[Theorem]{Lemma}
\newtheorem{Proposition}[Theorem]{Proposition}
\newtheorem{Corollary}[Theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{Example}[Theorem]{Example}

\journal{Hexagon}

\begin{document}

\begin{frontmatter}

\title{Powers of a Prime in the Image of Summatory Valuation Functions}

\author{Frank Vega}

\address{Information Physics Institute, 840 W 67th St, Hialeah, FL 33012, USA}

\ead{vega.frank@gmail.com}

\begin{abstract}
J.-L. Nicolas asked how often a power of $2$ belongs to the image of $c(n)=\sum_{k\le n}2^{v_2(k)}$, where $v_2$ is the $2$-adic valuation, and showed that the number $A(x)$ of exponents $a\le x$ with $2^a$ in the image and the number $B(x)$ of the other exponents both tend to infinity. We prove that $2^a$ lies in the image of $c$ if and only if $2^{a+3}$ is a sum of distinct terms of the superincreasing sequence $(j2^j)_{j\ge1}$. For every exponent there is at most one possible largest term $K$, given by $K+\lceil\log_2K\rceil=a+3$, and membership is then decided by an explicit recursion on pairs of integers at most $a+3$, in at most $a+1$ steps. The exponents without such a $K$ and the exponents decided in at most one step form explicit infinite families, described completely, which contain the three families of Nicolas. The states of the recursion form a forest and the set of successful states is symmetric; this yields further explicit families and the bounds $A(x)\ge(3.9655\ldots+o(1))\log_2x$ and $B(x)\ge(2.8178\ldots+o(1))\log_2x$, whereas the families of Nicolas give the constants $\frac12$ and $\frac32$. The reduction, the unique candidate, the recursion and the symmetry extend to $c_p(n)=\sum_{k\le n}p^{v_p(k)}$ for every prime $p$. Computations in exact integer arithmetic reproduce the table of Nicolas and give $A(x)$ for $x\le262000$, with $A(x)/x$ between $0.5132$ and $0.8750$ for $x=1000,2000,\dots,262000$.
\end{abstract}


\end{frontmatter}


\section{Introduction}
\label{sec:intro}
For a positive integer $k$ let $v_2(k)$ denote the exponent of $2$ in $k$. In a joint paper with J.~Dixmier~\cite{dixmiernicolas2002}, J.-L.~Nicolas considered the function
\begin{equation}
\label{eq:cdef}
c(n)=\sum_{k=1}^{n}2^{v_2(k)},\qquad n\ge1,
\end{equation}
which is the exponent of $1+X$ in the factorization of $(1+X)(1+X^2)\cdots(1+X^n)$ into irreducible factors over $\mathbb{F}_2[X]$, and in his list of open questions~\cite{nicolas2005open} he asked how often a power of $2$ belongs to the image of $c$. The sequence $(c(n))_{n\ge1}=1,3,4,8,9,11,12,20,\dots$ of the partial sums of the highest power of $2$ dividing $k$ is the sequence M2344 of the encyclopedia of Sloane and Plouffe~\cite{sloaneplouffe1995}. It satisfies the recurrence $c(2n)=2c(n)+n$ and the formulas $c(2^r)=2^{r-1}(r+2)$ and $c(2^r-1)=r2^{r-1}$~\cite{nicolas2005open}, and the recurrence splits at half, a class of recurrences whose identities and periodic oscillations are studied by Hwang, Janson and Tsai~\cite{hwangjansontsai2024}. With
\begin{equation}
\label{eq:Adef}
\mathcal{A}=\{a\ge0:\ 2^a\in c(\mathbb{N})\},\qquad A(x)=\#\{a\in\mathcal{A}:\ a\le x\},\qquad B(x)=\#\{a\in\mathbb{Z}\cap[0,x]:\ a\notin\mathcal{A}\},
\end{equation}
Nicolas showed that $A(x)\to\infty$ and $B(x)\to\infty$, and asked whether the behaviour of $A(x)$ can be made precise; his table gives, for instance, the values $635$ for $x=1000$ and $5963$ for $x=10000$~\cite{nicolas2005open}, which are the numbers of exponents $1\le a\le x$ in $\mathcal{A}$, that is $A(x)-1$ in the notation~\eqref{eq:Adef}, since $c(1)=2^0$ (Section~\ref{sec:experiments}). He obtained these limits from three families: $2^a\notin c(\mathbb{N})$ when $a=2^r+r-2$; $a+(2^a-11)/3\in\mathcal{A}$ for odd $a\ge3$; and $a+(2^a-10)/3\notin\mathcal{A}$ for even $a\ge4$~\cite{nicolas2005open}.

The same list contains a question on a family of fractions, namely the size of the largest numerator $A(N)$ of $\prod_{n\le N}((n+1)/n)^{\varepsilon(n)}$ with $\varepsilon(n)\in\{-1,0,1\}$; for that question de la Bret\`eche, Pomerance and Tenenbaum proved $\log A(N)=\{\kappa+o(1)\}N\log N$ with an explicit constant $\kappa\approx0.107005$~\cite{bretechepomerancetenenbaum2005}. The present paper is concerned with the question on $c(n)$ only.

\subsection{Related work}
\label{subsec:related}
The sequence $(c(n))_{n\ge1}$ is the entry A006520 of the On-Line Encyclopedia of Integer Sequences~\cite{oeisA006520}, where it is described as the sequence of the partial sums of the highest power of $2$ dividing $k$ and where the formula $c(n)=n+\sum_{k\ge1}2^{k-1}\lfloor n/2^k\rfloor$ is recorded. The relations $c(2n)=2c(n)+n$ and $c(2n+1)=2c(n)+n+1$, the second of which follows from the first because $v_2(2n+1)=0$, show that the $\mathbb{Z}$-module generated by the three sequences $(c(n))_{n\ge0}$, $(n)_{n\ge0}$ and $(1)_{n\ge0}$, with $c(0)=0$, is stable under the substitutions $n\mapsto2n$ and $n\mapsto2n+1$; hence $(c(n))_{n\ge0}$ is a $2$-regular sequence in the sense of Allouche and Shallit~\cite{alloucheshallit1992}. In the same way, for a prime $p$ the function $c_p$ of Section~\ref{sec:primes} satisfies $c_p(pn+r)=p\,c_p(n)+(p-1)n+r$ for $0\le r\le p-1$, by Lemma~\ref{lem:cp}(1) and because the integers $pn+1,\dots,pn+r$ are prime to $p$, so that $(c_p(n))_{n\ge0}$ is a $p$-regular sequence. The identities and the asymptotic oscillations of the solutions of recurrences splitting at half are the subject of~\cite{hwangjansontsai2024}; the question of Nicolas concerns the set of values of $c$. Nicolas~\cite{nicolas2005open} compares $c$ with the summatory function $S(n)=\sum_{k\le n}d(k)$ of the sum $d(k)$ of the binary digits of $k$: one has $S(2^r-1)=c(2^r-1)=r2^{r-1}$, the two functions are not equal, and he refers to the asymptotic study of $S(n)$ by Mellin transforms~\cite{flajoletetal1994}.

A sequence of positive integers is called superincreasing if each term is larger than the sum of all the preceding terms. For such a sequence, an integer has at most one representation as a sum of distinct terms, and the representation, if it exists, is obtained by taking at each step the largest term that does not exceed the remainder; the knapsack scheme of Merkle and Hellman rests on this property~\cite{merklehellman1978}. Lemma~\ref{lem:greedy} is this property for the sequence $(j2^j)_{j\ge1}$. Sections~\ref{sec:leading}--\ref{sec:states} use the special form $j2^j$ of the terms and the special form $2^b$ of the target, for which the greedy procedure becomes the recursion on pairs of small integers of Section~\ref{sec:recursion}.

With respect to the results of Nicolas, the comparison is the following. The three families of Nicolas contain $\frac12\log_2x+O(1)$ exponents $a\le x$ in $\mathcal{A}$ and $\frac32\log_2x+O(1)$ exponents $a\le x$ outside $\mathcal{A}$ (Proposition~\ref{prop:nicolascount}), and the families of the present paper contain at least $(3.9655\ldots+o(1))\log_2x$ exponents $a\le x$ in $\mathcal{A}$ and at least $(2.8178\ldots+o(1))\log_2x$ exponents $a\le x$ outside $\mathcal{A}$ (Theorem~\ref{thm:counting2}). Table~\ref{tab:allfam} gives the numbers of exponents of all these families up to $x=10^3,\dots,10^{12}$, together with the exact values of $A(x)$ and $B(x)$ for $x\le10^5$. Tables~\ref{tab:counting}, \ref{tab:counting65} and~\ref{tab:counting131} give $A(x)$ for $x\le260000$, and the values of Table~\ref{tab:counting} for $x\le10000$ coincide with the table of Nicolas.

\paragraph{Contributions} We prove the following results.
\begin{itemize}
\item The identity $c(n)=n+\frac12\sum_{i\in\mathcal{B}(n)}i\,2^{i}$, where $\mathcal{B}(n)$ is the set of positions of the binary digits $1$ of $n$, equivalently $c(n)=n+\sum_{k\ge1}2^{k-1}\lfloor n/2^k\rfloor$, and the equivalence $a\in\mathcal{A}\iff 2^{a+3}=\sum_{j\in T}j\,2^{j}$ for a finite set $T$ of positive integers (Lemma~\ref{lem:cformula}, Theorem~\ref{thm:equiv}).
\item The numbers $j2^j$ form a superincreasing sequence. Consequently, for every $a\ge0$ there is at most one integer $K\ge2$ that can be the largest element of $T$, namely the solution of $K+\lceil\log_2K\rceil=a+3$, and such a $K$ fails to exist exactly for $a=2^r+r-2$, $r\ge1$ (Theorem~\ref{thm:leading}). This recovers the first family of Nicolas and shows that it is the only obstruction of this kind.
\item A recursion on pairs of integers bounded by $a+3$ that decides whether $a\in\mathcal{A}$ in at most $a+1$ steps, without handling integers of size $2^a$ (Theorem~\ref{thm:step}, Corollary~\ref{cor:algo}).
\item Infinite explicit families of members of $\mathcal{A}$, given by the closed formula $c(2^{K-2}+2^{K-s-2})=2^{K+h-3}$ for $s=2^k$, $k\ge0$, $h\equiv k\pmod{2^{k+1}}$ and $K=(2^{h+s}+s)/(2^s+1)$ (Theorem~\ref{thm:members}), and infinite explicit families of non-members, indexed by $s=3$ and by $s=2^i$, $i\ge1$ (Theorem~\ref{thm:nonmembers}). The second and third families of Nicolas are the cases $s=1$ of Theorem~\ref{thm:members} and $s=2$ of Theorem~\ref{thm:nonmembers}. These families are complete in the following sense: they are exactly the exponents that Algorithm~\ref{alg:membership} decides in at most one iteration (Theorem~\ref{thm:firststep}).
\item Explicit lower bounds for both counting functions (Theorem~\ref{thm:counting}):
\[
A(x)\ge(2+o(1))\log_2x,\qquad B(x)\ge\Bigl(\frac54+\frac{E}{2}+o(1)\Bigr)\log_2x,\qquad E=\sum_{i\ge1}\frac{1}{2^i-1}=1.6066951\ldots,
\]
so that $\frac54+\frac E2=2.0533475\ldots$.
\item The states of the recursion form a forest: the roots are the states $(J,0)$, one at each level, and the failing states, whose number up to level $L$ is given by an explicit formula; each state $(J',w')$ has exactly $v_2(J'+1+w')$ children; and the initial states are the states with $J+1+w$ a power of $2$ (Theorem~\ref{thm:forest}). The root of the tree of a successful state is determined by the least element of its representing set, and exactly half of the successful states of each level lie in the tree of the root $(1,0)$ (Proposition~\ref{prop:roots}). The sets $S_J$ satisfy the recursion $S_J=\{c/2:\ c\in S_{J-1}\text{ even}\}\cup\{(c+J)/2:\ c\in S_{J-1}\text{ odd}\}$ for odd $J$ and $S_J=\{c/2,\ c/2+J/2:\ c\in S_{J-1}\text{ even}\}$ for even $J$; in particular $S_J$ is periodic with period $J/2$ for even $J$ (Theorem~\ref{thm:bottomup}). The symmetry yields three further explicit families, among them $c(2^{2^r}-1)=2^{2^r+r-1}$ (Theorem~\ref{thm:symfamilies}), and the improved bounds $A(x)\ge(3.9655\ldots+o(1))\log_2x$ and $B(x)\ge(2.8178\ldots+o(1))\log_2x$ (Theorem~\ref{thm:counting2}). For the sets $S_J$ of successful states, which are the states in the trees of the roots $(J,0)$, the number $N(J)=|S_J|$ counts the sets $T\subseteq\{1,\dots,J\}$ with $\sum_{j\in T}j2^j\equiv0\pmod{2^{J+1}}$, $S_J$ is symmetric under $w\mapsto J-1-w$, $N(2k+1)=N(2k)$, and $4\mid N(J)$ for $J\ge4$ (Section~\ref{sec:states}).
\item The analogue for every prime $p$ (Section~\ref{sec:primes}), with the complete description of the immediate failures, the bottom-up recursion and the symmetry $w\mapsto(p-1)K-w$ (Theorems~\ref{thm:immediate} and~\ref{thm:primebottomup}): $c_p(n)=\sum_{k\le n}p^{v_p(k)}$ is the exponent of $1-X$ in $(1-X)\cdots(1-X^n)$ over $\mathbb{F}_p[X]$; the reduction to digit sums of the numbers $p^i((p-1)i+p)$, the unique candidate, the exponents $(p^g-1)/(p-1)+g-1$ without candidate, the recursion, and explicit families, among them a family of non-members with no analogue for $p=2$ (Theorems~\ref{thm:primes}, \ref{thm:primestep} and~\ref{thm:primefamilies}). For a general prime, the exponents classified completely are those decided before the first step of the recursion: the exponents without candidate, the exponents accepted without any step (Proposition~\ref{prop:primezero}) and the immediate failures; the classification of the exponents decided in exactly one step (Theorem~\ref{thm:firststep}(2) and~(3)) and the forest of Theorem~\ref{thm:forest} are proved for $p=2$ only. Table~\ref{tab:scope} compares the two cases.
\item Experiments (Section~\ref{sec:experiments}) with exact integer arithmetic: a verification of the statements above by three independent methods, among them a brute-force search over $n\le2^{24}$; the values of $A(x)$ and $B(x)$ for $x\le20000$, which agree with the table of Nicolas; the sets $S_J$ for $J\le65536$, from which $A(x)$ is obtained for $x\le65000$; the proportion of exponents in $\mathcal{A}$ among the candidates $K\in(2^{h-1},2^h]$ for $h\le16$; and the sets $S_J$ for $J\le262144$ computed with the recursion of Theorem~\ref{thm:bottomup}, from which $A(x)$ is obtained for $x\le262000$.
\end{itemize}

Section~\ref{subsec:related} places the results in the literature, Section~\ref{sec:reformulation} proves the identity and the equivalence, Section~\ref{sec:leading} treats the largest element of $T$, Section~\ref{sec:recursion} gives the recursion, Sections~\ref{sec:members} and~\ref{sec:nonmembers} give the explicit families, Section~\ref{sec:counting} proves the counting bounds, Section~\ref{sec:states} studies the successful states, Section~\ref{sec:primes} treats an arbitrary prime, Section~\ref{sec:experiments} reports the experiments and Section~\ref{sec:conclusion} concludes.

\paragraph{Logical dependencies} The main results depend on each other as follows. Lemma~\ref{lem:cformula} gives Theorem~\ref{thm:equiv}. Lemmas~\ref{lem:sum} and~\ref{lem:greedy} give Theorem~\ref{thm:leading}. Theorem~\ref{thm:step} follows from Lemmas~\ref{lem:sum} and~\ref{lem:greedy}, and with Theorems~\ref{thm:equiv} and~\ref{thm:leading} it gives Corollary~\ref{cor:algo}; Lemma~\ref{lem:least} is a complement to Theorem~\ref{thm:step}. Theorem~\ref{thm:members} uses only Lemma~\ref{lem:cformula}, and Theorem~\ref{thm:nonmembers} uses Theorem~\ref{thm:step} and Lemma~\ref{lem:least}. Theorem~\ref{thm:firststep} follows from Lemmas~\ref{lem:least} and~\ref{lem:order} and Theorems~\ref{thm:members} and~\ref{thm:nonmembers}, and Proposition~\ref{prop:nicolasfamilies} identifies the families of Nicolas among these. Theorem~\ref{thm:counting} counts the exponents of Theorems~\ref{thm:leading}, \ref{thm:members} and~\ref{thm:nonmembers}. In Section~\ref{sec:states}, Propositions~\ref{prop:Ncount}, \ref{prop:symmetry} and~\ref{prop:Npairs} and Theorem~\ref{thm:bottomup} follow from Lemmas~\ref{lem:sum} and~\ref{lem:greedy}; Theorem~\ref{thm:forest} follows from Theorem~\ref{thm:step} and Lemma~\ref{lem:least}, and Proposition~\ref{prop:roots} from Theorem~\ref{thm:forest} and Proposition~\ref{prop:symmetry}; Theorem~\ref{thm:symfamilies} follows from Theorem~\ref{thm:forest} and Proposition~\ref{prop:symmetry}, and Theorem~\ref{thm:counting2} from Theorems~\ref{thm:counting} and~\ref{thm:symfamilies}. Section~\ref{sec:primes} is independent of Sections~\ref{sec:leading}--\ref{sec:states}: Lemma~\ref{lem:cp} gives Theorem~\ref{thm:primes}, which gives Theorems~\ref{thm:primestep} and~\ref{thm:primebottomup}; Theorems~\ref{thm:primefamilies} and~\ref{thm:immediate} and Proposition~\ref{prop:primezero} follow from Theorems~\ref{thm:primes} and~\ref{thm:primestep}.

\paragraph{Notation} $\mathbb{N}=\{1,2,3,\dots\}$. For $n\ge1$, $\mathcal{B}(n)\subset\{0,1,2,\dots\}$ is the set of positions of the digits $1$ in the binary expansion of $n$, so that $n=\sum_{i\in\mathcal{B}(n)}2^i$. For $J\ge0$ we put
\begin{equation}
\label{eq:EJ}
\mathcal{E}_J=\Bigl\{\sum_{j\in T}j\,2^{j}:\ T\subseteq\{1,\dots,J\}\Bigr\},\qquad \mathcal{E}=\bigcup_{J\ge0}\mathcal{E}_J,
\end{equation}
with $\mathcal{E}_0=\{0\}$ (empty sum). Thus $\mathcal{E}_J$ and $\mathcal{E}$ are sets of nonnegative integers, namely the values of the sums, and not sets of index sets; and $\mathcal{E}_0\subseteq\mathcal{E}_1\subseteq\mathcal{E}_2\subseteq\cdots$. We say that a finite set $T$ of positive integers \emph{represents} the integer $V$ if $\sum_{j\in T}j\,2^{j}=V$. Hence $V\in\mathcal{E}_J$ means that $V$ is represented by some $T\subseteq\{1,\dots,J\}$, and $V\in\mathcal{E}$ means that $V$ is represented by some finite set $T$ of positive integers. By Lemma~\ref{lem:greedy}, the set representing a given integer is unique, so that $T\mapsto\sum_{j\in T}j\,2^{j}$ is a bijection from the set of the subsets of $\{1,\dots,J\}$ onto $\mathcal{E}_J$; we call this $T$ \emph{the} set representing $V$. The index sets are always denoted by $T$ or $U$, and the integers they represent by $V$. The counting function $A(x)$ of~\eqref{eq:Adef} includes the exponent $a=0$, because $c(1)=2^0$; the values of the table of Nicolas~\cite{nicolas2005open} are the numbers $A(x)-1$ of exponents $1\le a\le x$ in $\mathcal{A}$. Table~\ref{tab:notation} lists the notation of the paper.

As an illustration of the notation, take $a=5$. We have $2^{a+3}=256=5\cdot2^5+4\cdot2^4+3\cdot2^3+2\cdot2^2$, so the set $T=\{2,3,4,5\}$ represents $2^8$, and $2^8\in\mathcal{E}_5\subseteq\mathcal{E}$. The largest element of $T$ is $K=5$, with $h(K)=3$ and $\beta(K)=8=a+3$, so $K$ is the candidate of $a$, and the initial state of $a$ is $(K-1,2^{h(K)}-K)=(4,3)$. The integer $n=\sum_{j\in T}2^{j-2}=15$ satisfies $c(15)=32=2^5$, so $5\in\mathcal{A}$ (Theorem~\ref{thm:equiv} and Example~\ref{ex:algo}).

\begin{table}[H]
\centering
\caption{Notation.}
\label{tab:notation}
\begin{tabular}{lp{0.66\textwidth}}
\toprule
Symbol & Meaning\\
\midrule
$v_p(k)$ & exponent of the prime $p$ in the integer $k\ge1$\\
$c(n)$, $c_p(n)$ & $\sum_{k\le n}2^{v_2(k)}$ and $\sum_{k\le n}p^{v_p(k)}$ (\eqref{eq:cdef}, Section~\ref{sec:primes})\\
$\mathcal{A}$, $A(x)$, $B(x)$ & set of the exponents $a\ge0$ with $2^a\in c(\mathbb{N})$, and counting functions~\eqref{eq:Adef}\\
$\mathcal{B}(n)$ & set of the positions of the binary digits $1$ of $n$\\
$\mathcal{E}_J$, $\mathcal{E}$ & sets of the integers $\sum_{j\in T}j2^j$ with $T\subseteq\{1,\dots,J\}$, and their union~\eqref{eq:EJ}\\
$T$ represents $V$ & $\sum_{j\in T}j2^j=V$\\
$h(K)$, $\beta(K)$ & $\lceil\log_2K\rceil$ and $K+h(K)$~\eqref{eq:beta}\\
candidate $K$ of $a$ & the integer $K\ge2$ with $\beta(K)=a+3$, if it exists (Theorem~\ref{thm:leading})\\
state $(J,w)$ & pair of integers with $J\ge1$ and $0\le w\le J-1$; successful if $2^{J+1}w\in\mathcal{E}_J$ (Section~\ref{sec:recursion})\\
initial state of $a$ & the state $(K-1,2^{h(K)}-K)$, where $K$ is the candidate of $a$\\
$s$ & least integer $\sigma\ge1$ with $2^\sigma w+\sigma\ge J+1$, for a state $(J,w)$ with $w\ge1$ (Theorem~\ref{thm:step})\\
failing state & state $(J,w)$ with $w\ge1$ and $2^{s-1}w+s=J+1$ (Theorem~\ref{thm:step})\\
$\Phi(J,w)$ & the state $(J-s,2^sw+s-J-1)$, for a state $(J,w)$ with $w\ge1$ that does not fail (Section~\ref{sec:states})\\
$S_J$, $N(J)$, $F(J)$ & set and number of the successful states $(J,w)$, and number of the failing states $(J,w)$ (Section~\ref{sec:states})\\
$\mathcal{A}_p$, $A_p(x)$, $B_p(x)$ & analogues of $\mathcal{A}$, $A(x)$, $B(x)$ for $c_p$ (Section~\ref{sec:primes})\\
$t_i$, $\mathcal{E}^{(p)}_K$ & $p^i((p-1)i+p)$, and set of the sums $\sum_{0\le i<K}d_it_i$ with $0\le d_i\le p-1$\\
$g(K)$, $u_K$ & least integer $g\ge1$ with $p^g\ge(p-1)(K+1)+1$, and $(p-1)K+p$\\
$p$-state $(K,w)$ & pair of integers with $K\ge0$ and $0\le w\le(p-1)K$; successful if $p^Kw\in\mathcal{E}^{(p)}_K$\\
$S^{(p)}_K$, $N_p(K)$ & set and number of the successful $p$-states $(K,w)$\\
\bottomrule
\end{tabular}
\end{table}

\section{The function $c(n)$ and sums of $j2^j$}
\label{sec:reformulation}
\begin{Lemma}
\label{lem:cformula}
For every $r\ge0$, $c(2^r)=2^{r-1}(r+2)$, and for every $n\ge1$,
\begin{equation}
\label{eq:cformula}
c(n)=\sum_{i\in\mathcal{B}(n)}2^{i-1}(i+2)=n+\frac12\sum_{i\in\mathcal{B}(n)}i\,2^{i}.
\end{equation}
\end{Lemma}
\begin{proof}
For $r\ge0$, the number of $k\in[1,2^r-1]$ with $v_2(k)=v$ is $2^{r-1-v}$ for $0\le v\le r-1$, so $c(2^r-1)=\sum_{v=0}^{r-1}2^v2^{r-1-v}=r2^{r-1}$ and $c(2^r)=r2^{r-1}+2^r=2^{r-1}(r+2)$. If $m\ge0$ and $1\le s<2^m$, then $v_2(2^m+k)=v_2(k)$ for $1\le k\le s$, hence $c(2^m+s)=c(2^m)+c(s)$. Writing $n=2^{n_1}+\dots+2^{n_t}$ with $n_1>\dots>n_t$ and applying this relation $t-1$ times gives $c(n)=\sum_{l=1}^{t}c(2^{n_l})=\sum_{i\in\mathcal{B}(n)}2^{i-1}(i+2)$. Finally $2^{i-1}(i+2)=\frac12 i2^i+2^i$ and $\sum_{i\in\mathcal{B}(n)}2^i=n$.
\end{proof}

The first equality of~\eqref{eq:cformula} is formula (7.4) of~\cite{nicolas2005open}. The second form is equivalent to $c(n)=n+\sum_{k\ge1}2^{k-1}\lfloor n/2^k\rfloor$: since $\lfloor n/2^k\rfloor=\sum_{i\in\mathcal{B}(n),\,i\ge k}2^{i-k}$,
\[
\sum_{k\ge1}2^{k-1}\Bigl\lfloor\frac{n}{2^k}\Bigr\rfloor=\sum_{i\in\mathcal{B}(n)}\sum_{k=1}^{i}2^{k-1}2^{i-k}=\sum_{i\in\mathcal{B}(n)}i\,2^{i-1}.
\]
The binary form $\frac12\sum_{i\in\mathcal{B}(n)}i2^i$ is the one used below.

\begin{Theorem}
\label{thm:equiv}
Let $a\ge0$. Then $a\in\mathcal{A}$ if and only if $2^{a+3}\in\mathcal{E}$. More precisely, if $T$ is a finite set of positive integers with $\sum_{j\in T}j2^j=2^{a+3}$, then $1\notin T$, and $n=\sum_{j\in T}2^{j-2}$ satisfies $c(n)=2^a$; conversely, if $c(n)=2^a$, then $T=\mathcal{B}(n)+2$ satisfies $\sum_{j\in T}j2^j=2^{a+3}$.
\end{Theorem}
\begin{proof}
By~\eqref{eq:cformula}, $8c(n)=\sum_{i\in\mathcal{B}(n)}(i+2)2^{i+2}=\sum_{j\in\mathcal{B}(n)+2}j2^j$, which gives the converse part. For the direct part, every $j\ge2$ gives $j2^j\equiv0\pmod8$, while $1\cdot2^1=2$; since $2^{a+3}\equiv0\pmod 8$, $1\notin T$. As $2^{a+3}>0$, $T\neq\emptyset$, so $n=\sum_{j\in T}2^{j-2}$ is a positive integer with $\mathcal{B}(n)=T-2$, and $8c(n)=\sum_{j\in T}j2^j=2^{a+3}$.
\end{proof}

\section{The largest element of $T$}
\label{sec:leading}
\begin{Lemma}
\label{lem:sum}
For every $J\ge0$, $\sum_{j=1}^{J}j2^j=(J-1)2^{J+1}+2$. In particular $\max\mathcal{E}_J=(J-1)2^{J+1}+2<(J+1)2^{J+1}$.
\end{Lemma}
\begin{proof}
The identity holds for $J=0$, and if it holds for $J$, then $(J-1)2^{J+1}+2+(J+1)2^{J+1}=J2^{J+2}+2$. The inequality is $2<2^{J+2}$.
\end{proof}

\begin{Lemma}
\label{lem:greedy}
Let $J\ge1$ and $V\in\mathcal{E}_J$ with $V>0$, and let $T\subseteq\{1,\dots,J\}$ with $\sum_{i\in T}i2^i=V$. Then $\max T$ is the largest $j\in\{1,\dots,J\}$ with $j2^j\le V$, and $T$ is unique. Consequently, if $V>0$ and $j$ is the largest element of $\{1,\dots,J\}$ with $j2^j\le V$, then $V\in\mathcal{E}_J$ if and only if $V-j2^j\in\mathcal{E}_{j-1}$.
\end{Lemma}
\begin{proof}
Let $m=\max T$, so $m2^m\le V$. If some $j$ with $m<j\le J$ satisfied $j2^j\le V$, Lemma~\ref{lem:sum} would give $V\le\sum_{i=1}^{m}i2^i<(m+1)2^{m+1}\le j2^j\le V$, a contradiction. Hence $m$ is determined by $V$, and uniqueness of $T$ follows by induction on $|T|$ applied to $V-m2^m\in\mathcal{E}_{m-1}$. For the last statement, if $V\in\mathcal{E}_J$ the representing set has largest element $j$, so $V-j2^j\in\mathcal{E}_{j-1}$; conversely, adding $j$ to a set representing $V-j2^j$ in $\mathcal{E}_{j-1}$ represents $V$ in $\mathcal{E}_J$.
\end{proof}

For $K\ge2$ put
\begin{equation}
\label{eq:beta}
h(K)=\lceil\log_2K\rceil,\qquad \beta(K)=K+h(K).
\end{equation}

\begin{Theorem}
\label{thm:leading}
Let $b\ge3$.
\begin{enumerate}
\item If $2^b\in\mathcal{E}$ and $T$ is the set representing $2^b$, then $K=\max T$ satisfies $K\ge2$ and $\beta(K)=b$.
\item The map $\beta$ is strictly increasing on $\{2,3,\dots\}$, and $\{b\ge3\}\setminus\beta(\{2,3,\dots\})=\{2^r+r+1:\ r\ge1\}$.
\item If $b=\beta(K)$ and $h=h(K)$, then $0\le2^h-K\le K-2$, and $2^b\in\mathcal{E}$ if and only if $2^K(2^h-K)\in\mathcal{E}_{K-1}$.
\end{enumerate}
In particular, for $a\ge0$: if $a=2^r+r-2$ with $r\ge1$, then $a\notin\mathcal{A}$; otherwise there is exactly one $K\ge2$ with $\beta(K)=a+3$, and $a\in\mathcal{A}$ if and only if $2^K(2^{h(K)}-K)\in\mathcal{E}_{K-1}$.
\end{Theorem}
\begin{proof}
(1) Since $K=\max T$, we have $K\in T\subseteq\{1,\dots,K\}$. The term $K2^K$ is one of the terms of the sum $\sum_{j\in T}j2^j=2^b$, and all the terms are positive, so $2^b\ge K2^K$. On the other hand the sum over $T$ is at most the sum over all of $\{1,\dots,K\}$, which equals $(K-1)2^{K+1}+2$ by Lemma~\ref{lem:sum} with $J=K$. Hence
\[
K2^K\le2^b\le(K-1)2^{K+1}+2.
\]
If $K=1$ this reads $2\le2^b\le2$, so $b=1$, contradicting $b\ge3$; so $K\ge2$. Put $g=b-K$ and divide the two inequalities by $2^K$:
\[
K\le2^g\le2K-2+2^{1-K}.
\]
The left inequality gives $2^g\ge K\ge2$, so $g\ge1$ and $2^g$ is an integer. Since $0<2^{1-K}<1$ and $2^g$ and $2K-2$ are integers, the right inequality gives $2^g\le2K-2<2K$. Thus $2^{g-1}<K\le2^g$, that is $g=\lceil\log_2K\rceil=h(K)$ and $b=K+g=\beta(K)$.

(2) $\beta(K+1)-\beta(K)=1+\lceil\log_2(K+1)\rceil-\lceil\log_2K\rceil$, and $\lceil\log_2(K+1)\rceil>\lceil\log_2K\rceil$ exactly when $K$ is a power of $2$, in which case the difference of the ceilings is $1$. Hence $\beta$ increases by $1$ at each step except from $K=2^r$ to $K=2^r+1$, where $\beta(2^r)=2^r+r$ and $\beta(2^r+1)=2^r+r+2$; since $\beta(2)=3$, the values $b\ge3$ not taken are exactly $2^r+r+1$, $r\ge1$.

(3) Since $2^{h-1}<K\le2^h$, we have $K\ge2^{h-1}+1$, so $2^h\le2K-2$, which gives $0\le2^h-K\le K-2$. If $2^b\in\mathcal{E}$, part (1) and part (2) show that the largest element of the representing set is $K$, and Lemma~\ref{lem:greedy} gives $2^b-K2^K=2^K(2^h-K)\in\mathcal{E}_{K-1}$. Conversely, if $2^K(2^h-K)\in\mathcal{E}_{K-1}$, adding $K$ to the representing set represents $2^b$.

The final statement follows from Theorem~\ref{thm:equiv} with $b=a+3$.
\end{proof}

The exponents $a=2^r+r-2$ are those of the first family of Nicolas~\cite{nicolas2005open}. Theorem~\ref{thm:leading} shows that every other $a$ has exactly one candidate leading term, and that the candidates $K$ for $a\le x$ are the integers $2\le K\le K_{\max}(x)$, where $K_{\max}(x)$ is the largest $K$ with $\beta(K)\le x+3$.

\section{A recursion on small integers}
\label{sec:recursion}
By Theorem~\ref{thm:leading}(3), the membership of $a$ in $\mathcal{A}$ is the question whether $2^{J+1}w\in\mathcal{E}_J$ for the pair $(J,w)=(K-1,2^h-K)$, which satisfies $J\ge1$ and $0\le w\le J-1$. We call such a pair a \emph{state}, and we call it \emph{successful} if $2^{J+1}w\in\mathcal{E}_J$.

\begin{Theorem}
\label{thm:step}
Let $(J,w)$ be a state, that is $J\ge1$ and $0\le w\le J-1$.
\begin{enumerate}
\item If $w=0$, the state is successful.
\item If $w\ge1$, then $J\ge2$; let $s$ be the least integer $\sigma\ge1$ with $2^\sigma w+\sigma\ge J+1$. Then $1\le s\le J-1$, and:
\begin{enumerate}
\item if $2^{s-1}w+s=J+1$, the state is not successful;
\item otherwise $w'=2^sw+s-J-1$ satisfies $0\le w'\le J-s-1$, the pair $(J-s,w')$ is a state, and $(J,w)$ is successful if and only if $(J-s,w')$ is successful.
\end{enumerate}
\end{enumerate}
\end{Theorem}
\begin{proof}
(1) $0\in\mathcal{E}_J$. (2) Since $1\le w\le J-1$, $J\ge2$. For $\sigma=J-1$ we have $2^{J-1}w+J-1\ge2+J-1=J+1$, so $s$ exists and $s\le J-1$. Put $V=2^{J+1}w>0$ and $j=J+1-s$, so $2\le j\le J$. For $\sigma\in\{1,\dots,J\}$ and $i=J+1-\sigma$, the inequality $i2^i\le V$ is equivalent to $J+1-\sigma\le2^\sigma w$; hence the largest $i\le J$ with $i2^i\le V$ corresponds to the least admissible $\sigma$, that is $i=j$. By Lemma~\ref{lem:greedy}, $V\in\mathcal{E}_J$ if and only if $V-j2^j=2^j(2^sw-j)=2^jw'\in\mathcal{E}_{j-1}$, where $w'=2^sw-j=2^sw+s-J-1\ge0$.

We bound $w'$ from above. If $s=1$, then $w'=2w-J\le J-2=j-2$. If $s\ge2$, the minimality of $s$ gives $2^{s-1}w+s-1\le J$, hence $2^sw\le2J+2-2s$ and $w'\le J+1-s=j$. Moreover $w'=j-1$ would mean $2^sw=2j-1$, which is impossible because $2^sw$ is even. Therefore either $w'\le j-2$ or $w'=j$, and $w'=j$ is equivalent to $2^sw=2j$, that is $2^{s-1}w+s=J+1$ (which cannot occur for $s=1$ since $w\le J-1$).

In case (a), $w'=j$ and $2^jw'=j2^j>(j-2)2^j+2=\max\mathcal{E}_{j-1}$ by Lemma~\ref{lem:sum}, since $2^{j+1}>2$; hence $V\notin\mathcal{E}_J$. In case (b), $w'\le j-2=(J-s)-1$ and $J-s=j-1\ge1$, so $(J-s,w')$ is a state, and $2^jw'=2^{(J-s)+1}w'$, so $V\in\mathcal{E}_J$ if and only if $(J-s,w')$ is successful.
\end{proof}

\begin{algorithm}[H]
\caption{Membership of $a$ in $\mathcal{A}$}
\label{alg:membership}
\begin{algorithmic}[1]
\Require an integer $a\ge0$
\State $b\gets a+3$
\If{there is no $K\ge2$ with $K+\lceil\log_2K\rceil=b$}
\State \Return $a\notin\mathcal{A}$
\EndIf
\State $h\gets\lceil\log_2K\rceil$; $J\gets K-1$; $w\gets2^h-K$
\While{$w\ge1$}
\State $s\gets$ least $\sigma\ge1$ with $2^\sigma w+\sigma\ge J+1$
\If{$2^{s-1}w+s=J+1$}
\State \Return $a\notin\mathcal{A}$
\EndIf
\State $w\gets2^sw+s-J-1$; $J\gets J-s$
\EndWhile
\State \Return $a\in\mathcal{A}$
\end{algorithmic}
\end{algorithm}

\begin{Corollary}
\label{cor:algo}
Algorithm~\ref{alg:membership} decides whether $a\in\mathcal{A}$. It performs at most $K-2\le a+1$ iterations of the loop, and every integer it handles, other than the bound $2^h\le2K-2$ of the initial step, is at most $2K\le2a+6$. When it returns $a\in\mathcal{A}$, the indices $j=J+1-s$ produced at the successive iterations, together with $K$, form the set $T$ of Theorem~\ref{thm:equiv}, and $n=\sum_{j\in T}2^{j-2}$ satisfies $c(n)=2^a$.
\end{Corollary}
\begin{proof}
Correctness follows from Theorems~\ref{thm:leading} and~\ref{thm:step}. Each iteration decreases $J$ by $s\ge1$ and keeps $J\ge1$, starting from $J=K-1$, so there are at most $K-2$ iterations; $K\le\beta(K)-1=a+2$. Throughout, $0\le w\le J-1\le K-2$, and in the computation of $s$ only $\sigma\le s$ are tested, with $2^{\sigma}w+\sigma\le2^sw+s\le2J+2-s\le2K$ for $s\ge2$ by the proof of Theorem~\ref{thm:step}, and $2w+1\le2K$ for $s=1$. The last statement follows from the proof of Theorem~\ref{thm:step} and Lemma~\ref{lem:greedy}.
\end{proof}

\begin{Example}
\label{ex:algo}
For $a=5$, $b=8=\beta(5)$, $h=3$ and the initial state is $(4,3)$. The loop gives $s=1$ and $(3,2)$, then $s=1$ and $(2,1)$, then $s=1$ and $(1,0)$, so $5\in\mathcal{A}$ with $T=\{5,4,3,2\}$ and $n=2^3+2^2+2+1=15$; indeed $c(15)=32$~\cite{nicolas2005open}. For $a=6$, $b=9=\beta(6)$, $h=3$ and the initial state is $(5,2)$; here $s=2$ and $2^{1}\cdot2+2=6=J+1$, so $6\notin\mathcal{A}$.
\end{Example}

The following lemma isolates the monotonicity and minimality properties of the integer $s$ of Theorem~\ref{thm:step} that are used in Sections~\ref{sec:nonmembers} and~\ref{sec:states}. We say that a state $(J,w)$ with $w\ge1$ \emph{fails} if case (2a) of Theorem~\ref{thm:step} holds, that is if $2^{s-1}w+s=J+1$.

\begin{Lemma}
\label{lem:least}
Let $(J,w)$ be a state with $w\ge1$, put $f(\sigma)=2^\sigma w+\sigma$ for every integer $\sigma\ge0$, and let $s$ be the least integer $\sigma\ge1$ with $f(\sigma)\ge J+1$, as in Theorem~\ref{thm:step}.
\begin{enumerate}
\item The function $f$ is strictly increasing and $f(0)\le J-1$. Consequently an integer $\sigma\ge1$ is equal to $s$ if and only if $f(\sigma-1)\le J$ and $f(\sigma)\ge J+1$.
\item If $\sigma\ge1$ and $2^{\sigma}w+\sigma=J+1$, then $s=\sigma$, the state $(J,w)$ does not fail, and the state $(J-s,w')$ of Theorem~\ref{thm:step}(2b) is $(J-\sigma,0)$. Conversely, if $(J,w)$ does not fail and $w'=0$, then $2^sw+s=J+1$.
\item If $\sigma\ge2$ and $2^{\sigma-1}w+\sigma=J+1$, then $s=\sigma$ and the state $(J,w)$ fails. Conversely, if $(J,w)$ fails, then $s\ge2$ and $2^{s-1}w+s=J+1$.
\end{enumerate}
In particular, $(J,w)$ fails if and only if $2^{\sigma-1}w+\sigma=J+1$ for some integer $\sigma\ge2$, and $(J,w)$ reaches a state $(J',0)$ in one step of the recursion if and only if $2^{\sigma}w+\sigma=J+1$ for some integer $\sigma\ge1$; in both cases $\sigma$ is unique and equal to $s$.
\end{Lemma}
\begin{proof}
(1) For $\sigma\ge0$, $f(\sigma+1)-f(\sigma)=2^\sigma w+1>0$, and $f(0)=w\le J-1$. By definition, $\sigma\ge1$ equals $s$ if and only if $f(\sigma)\ge J+1$ and $f(\tau)\le J$ for all $1\le\tau<\sigma$; since $f$ is increasing and $f(0)\le J$, the second condition is $f(\sigma-1)\le J$.

(2) We have $f(\sigma)=J+1$ and $f(\sigma-1)<f(\sigma)=J+1$, so $s=\sigma$ by (1). Then $2^{s-1}w+s=J+1-2^{s-1}w<J+1$ because $w\ge1$, so the state does not fail, and $w'=2^sw+s-J-1=0$. The converse is the definition of $w'$.

(3) We have $f(\sigma-1)=2^{\sigma-1}w+\sigma-1=J$ and $f(\sigma)=2(J+1-\sigma)+\sigma=2J+2-\sigma$, which is at least $J+1$ because $J+1=2^{\sigma-1}w+\sigma>\sigma$. So $s=\sigma$ by (1), and $2^{s-1}w+s=J+1$ is the condition of case (2a). Conversely, if $(J,w)$ fails, then $2^{s-1}w+s=J+1$, and $s=1$ would give $w=J$, contradicting $w\le J-1$; so $s\ge2$.

The last statement follows from (2) and (3); the uniqueness of $\sigma$ holds because $\sigma=s$ in both cases.
\end{proof}

\section{Explicit members of $\mathcal{A}$}
\label{sec:members}
\begin{Theorem}
\label{thm:members}
\begin{enumerate}
\item For every $r\ge1$, $c\bigl(2^{2^r-2}\bigr)=2^{2^r+r-3}$; thus $2^r+r-3\in\mathcal{A}$.
\item Let $k\ge0$, $s=2^k$, and let $h\ge k+2$ with $h\equiv k\pmod{2^{k+1}}$. Then
\begin{equation}
\label{eq:Kmember}
K=\frac{2^{h+s}+s}{2^s+1}
\end{equation}
is an integer with $2^{h-1}<K<2^h$ and $K-s\ge2$, and
\begin{equation}
\label{eq:member}
c\bigl(2^{K-2}+2^{K-s-2}\bigr)=2^{K+h-3};
\end{equation}
thus $K+h-3=\beta(K)-3\in\mathcal{A}$.
\end{enumerate}
\end{Theorem}
\begin{proof}
(1) By Lemma~\ref{lem:cformula} with $m=2^r-2$, $c(2^m)=2^{m-1}(m+2)=2^{2^r-3}2^r$.

(2) Modulo $2^s+1$ we have $2^s\equiv-1$, hence $2^{2s}\equiv1$. Writing $h=k+2sq$ with $q\ge0$ we get $2^h\equiv2^k=s$, and therefore $2^{h+s}+s\equiv-2^h+s\equiv0\pmod{2^s+1}$, so $K$ is an integer. Next, $K=2^h-(2^h-s)/(2^s+1)$. Since $s=2^k<2^h$, $K<2^h$; since $2^s+1\ge3$, $(2^h-s)/(2^s+1)<2^{h-1}$, so $K>2^{h-1}$. As $h\ge k+2$, $s\le2^{h-2}$ and $K-s\ge2^{h-1}+1-2^{h-2}\ge2$. By Lemma~\ref{lem:cformula}, with $K-2>K-s-2\ge0$,
\[
c\bigl(2^{K-2}+2^{K-s-2}\bigr)=2^{K-3}K+2^{K-s-3}(K-s)=2^{K-s-3}\bigl(K(2^s+1)-s\bigr)=2^{K-s-3}2^{h+s}=2^{K+h-3}.
\]
Since $2^{h-1}<K<2^h$, $h=h(K)$ and $K+h=\beta(K)$.
\end{proof}

For $k=0$ ($s=1$) the condition is that $h\ge2$ is even, $K=(2^{h+1}+1)/3$, and the exponent is $K+h-3=(h+1)+(2^{h+1}-11)/3$; with $a=h+1$ this is the family $a+(2^a-11)/3$, $a$ odd, of Nicolas~\cite{nicolas2005open}. For $k=1$ ($s=2$), $h\equiv1\pmod4$; for instance $h=5$ gives $K=26$ and $c(2^{24}+2^{22})=2^{28}$.

The proof of Theorem~\ref{thm:members}(2) uses the residues of the powers of $2$ modulo $2^s+1$. The following lemma describes them completely; it is used in Section~\ref{sec:nonmembers}.

\begin{Lemma}
\label{lem:order}
Let $m\ge1$ and $N=2^m+1$.
\begin{enumerate}
\item Let $e\ge0$, and write $e=2mq+l$ or $e=2mq+m+l$ with integers $q\ge0$ and $0\le l\le m-1$. Then $2^e\equiv2^l\pmod N$ in the first case and $2^e\equiv N-2^l\pmod N$ in the second case.
\item The $2m$ integers $2^l$ and $N-2^l$, $0\le l\le m-1$, are distinct and belong to $\{1,\dots,N-1\}$.
\item Let $t$ be an integer with $1\le t\le N-1$ and let $e\ge0$. Then $2^e\equiv t\pmod N$ if and only if, for some $0\le l\le m-1$, either $t=2^l$ and $e\equiv l\pmod{2m}$, or $t=N-2^l$ and $e\equiv m+l\pmod{2m}$.
\end{enumerate}
\end{Lemma}
\begin{proof}
(1) Since $2^m\equiv-1\pmod N$, $2^{2m}\equiv1\pmod N$, so $2^{2mq+l}\equiv2^l$ and $2^{2mq+m+l}\equiv-2^l\equiv N-2^l\pmod N$. (2) For $0\le l\le m-1$, $1\le2^l\le2^{m-1}$ and $2^{m-1}+1\le N-2^l\le2^m=N-1$; the integers $2^l$ are distinct, the integers $N-2^l$ are distinct, and every integer of the first kind is smaller than every integer of the second kind. (3) Every $e\ge0$ has exactly one of the two forms of (1), according to the residue of $e$ modulo $2m$. By (1), the residue of $2^e$ in $\{1,\dots,N-1\}$ is $2^l$ or $N-2^l$, and by (2) this residue determines the form and the integer $l$.
\end{proof}

\section{Explicit non-members of $\mathcal{A}$}
\label{sec:nonmembers}
\begin{Theorem}
\label{thm:nonmembers}
Let $s\ge2$ and $h\ge1$ with $s<2^h$ and $2^h\equiv s\pmod{2^{s-1}+1}$. Then
\begin{equation}
\label{eq:Knon}
K=\frac{2^{h+s-1}+s}{2^{s-1}+1}
\end{equation}
is an integer with $2^{h-1}<K<2^h$, and $K+h-3=\beta(K)-3\notin\mathcal{A}$. The hypotheses hold in the following cases:
\begin{enumerate}
\item $s=2^i$ with $i\ge1$, and $h>i$ with $h\equiv i\pmod{2(2^i-1)}$;
\item $s=3$, and $h\equiv3\pmod4$.
\end{enumerate}
\end{Theorem}
\begin{proof}
Put $M=2^{s-1}+1$. Since $2^{s-1}\equiv-1\pmod M$, $2^{h+s-1}+s\equiv-2^h+s\equiv0\pmod M$, so $K$ is an integer. As $K=2^h-(2^h-s)/M$ with $0<2^h-s$ and $M\ge3$, we get $2^{h-1}<K<2^h$, hence $h=h(K)$ and $K+h=\beta(K)$. By Theorem~\ref{thm:equiv} and Theorem~\ref{thm:leading}, $K+h-3\in\mathcal{A}$ if and only if the state $(J,w)=(K-1,2^h-K)$ is successful. Here $w\ge1$, and $K\ge3$ because $s\ge2$ and $s<2^h$ force $h\ge2$; so $J\ge2$. The definition of $K$ is equivalent to $K(2^{s-1}+1)=2^{h+s-1}+s$, that is
\[
2^{s-1}w+s=K=J+1.
\]
Since $s\ge2$, Lemma~\ref{lem:least}(3) shows that $s$ is the least $\sigma\ge1$ with $2^\sigma w+\sigma\ge J+1$ and that the state $(J,w)$ fails. Hence Theorem~\ref{thm:step}(2a) applies, and the state is not successful.

Case (1): $M=2^{s-1}+1$ with $s=2^i$, so $2^{2(s-1)}\equiv1\pmod M$ and $h=i+2(s-1)q$ gives $2^h\equiv2^i=s$; and $s=2^i<2^h$ because $h>i$. Case (2): $M=5$, $2^4\equiv1$ and $2^3\equiv3\pmod5$, so $h\equiv3\pmod4$ gives $2^h\equiv3=s$; and $3<2^h$ because $h\ge3$.
\end{proof}

For $s=2$ the condition is that $h\ge3$ is odd, $K=(2^{h+1}+2)/3$, and the exponent is $K+h-3=(h+1)+(2^{h+1}-10)/3$; with $a=h+1$ this is the family $a+(2^a-10)/3$, $a$ even, of Nicolas~\cite{nicolas2005open}. For $s=3$ and $h=3$, $K=7$ and $7\notin\mathcal{A}$; for $s=4$ and $h=8$, $K=228$ and $233\notin\mathcal{A}$.

The families of Theorems~\ref{thm:members} and~\ref{thm:nonmembers} are exactly the exponents decided by at most one iteration of Algorithm~\ref{alg:membership}.

\begin{Theorem}
\label{thm:firststep}
Let $a\ge0$ have a candidate $K$ (Theorem~\ref{thm:leading}), let $h=h(K)$, and let $(J,w)=(K-1,2^h-K)$ be the initial state.
\begin{enumerate}
\item Algorithm~\ref{alg:membership} returns $a\in\mathcal{A}$ without any iteration if and only if $K=2^h$, that is, $a$ is an exponent of Theorem~\ref{thm:members}(1).
\item Algorithm~\ref{alg:membership} returns $a\in\mathcal{A}$ after exactly one iteration if and only if $a$ is an exponent of Theorem~\ref{thm:members}(2), that is, $K=(2^{h+s}+s)/(2^s+1)$ with $s=2^k$, $k\ge0$, $h\ge k+2$ and $h\equiv k\pmod{2^{k+1}}$.
\item Algorithm~\ref{alg:membership} returns $a\notin\mathcal{A}$ at its first iteration if and only if $a$ is an exponent of Theorem~\ref{thm:nonmembers}(1) or~(2), that is, $K=(2^{h+s-1}+s)/(2^{s-1}+1)$ with either $s=2^i$, $i\ge1$, $h>i$ and $h\equiv i\pmod{2(2^i-1)}$, or $s=3$ and $h\equiv3\pmod4$.
\end{enumerate}
\end{Theorem}
\begin{proof}
Throughout the proof, $w=2^h-K$ and $J+1=K$, and $2^{h-1}<K\le2^h$.

(1) The loop of Algorithm~\ref{alg:membership} is not entered if and only if $w=0$, that is $K=2^h$. The exponents with candidate $2^h$, $h\ge1$, are $\beta(2^h)-3=2^h+h-3$, which are the exponents of Theorem~\ref{thm:members}(1).

(2) Suppose $w\ge1$.

Step 1. Algorithm~\ref{alg:membership} returns $a\in\mathcal{A}$ after exactly one iteration if and only if the initial state does not fail and its first iteration gives $w'=0$. By Lemma~\ref{lem:least}(2), this holds if and only if there is an integer $s\ge1$ with
\begin{equation}
\label{eq:onestep}
2^s(2^h-K)+s=K,
\end{equation}
and then $s$ is the integer computed by the algorithm.

Step 2. Equation~\eqref{eq:onestep} is $K(2^s+1)=2^{h+s}+s$. Since $2^s\equiv-1\pmod{2^s+1}$, we have $2^{h+s}+s\equiv-2^h+s\pmod{2^s+1}$; hence, for given $s$ and $h$, an integer $K$ satisfying~\eqref{eq:onestep} exists if and only if $2^h\equiv s\pmod{2^s+1}$, and then $K=(2^{h+s}+s)/(2^s+1)=2^h-(2^h-s)/(2^s+1)$, so that $w=(2^h-s)/(2^s+1)$. In particular $w\ge1$ if and only if $s<2^h$.

Step 3. We apply Lemma~\ref{lem:order}(3) with $m=s$, $N=2^s+1$, $t=s$ and $e=h$; note that $1\le s\le N-1$. The congruence $2^h\equiv s\pmod N$ holds if and only if, for some $0\le l\le s-1$, either $s=2^l$ and $h\equiv l\pmod{2s}$, or $s=N-2^l$ and $h\equiv s+l\pmod{2s}$. The second alternative is impossible, because $N-2^l\ge2^s+1-2^{s-1}=2^{s-1}+1>s$. Hence $s=2^k$ for an integer $k\ge0$ (and $k\le s-1$ holds automatically), and $h\equiv k\pmod{2^{k+1}}$.

Step 4. The condition $s<2^h$ of Step 2 is $k<h$. Together with $h\equiv k\pmod{2^{k+1}}$ it gives $h\ge k+2^{k+1}\ge k+2$.

Step 5. By Steps 1--4, if the algorithm returns $a\in\mathcal{A}$ after exactly one iteration, then $K=(2^{h+s}+s)/(2^s+1)$ with $s=2^k$, $k\ge0$, $h\ge k+2$ and $h\equiv k\pmod{2^{k+1}}$, so $a=K+h-3$ is an exponent of Theorem~\ref{thm:members}(2). Conversely, let $k\ge0$, $s=2^k$, $h\ge k+2$ with $h\equiv k\pmod{2^{k+1}}$, and $K=(2^{h+s}+s)/(2^s+1)$. By Theorem~\ref{thm:members}(2), $K$ is an integer with $2^{h-1}<K<2^h$, so $h=h(K)$, $K$ is the candidate of $a=K+h-3$, $w=2^h-K\ge1$, and~\eqref{eq:onestep} holds; by Step 1 the algorithm returns $a\in\mathcal{A}$ after exactly one iteration.

(3) Suppose $w\ge1$.

Step 1. By Theorem~\ref{thm:step} and Lemma~\ref{lem:least}(3), Algorithm~\ref{alg:membership} returns $a\notin\mathcal{A}$ at its first iteration if and only if there is an integer $s\ge2$ with
\begin{equation}
\label{eq:onefail}
2^{s-1}(2^h-K)+s=K,
\end{equation}
and then $s$ is the integer computed by the algorithm.

Step 2. Put $M=2^{s-1}+1$. Equation~\eqref{eq:onefail} is $KM=2^{h+s-1}+s$. Since $2^{s-1}\equiv-1\pmod M$, an integer $K$ satisfying~\eqref{eq:onefail} exists if and only if $2^h\equiv s\pmod M$, and then $K=2^h-(2^h-s)/M$ and $w=(2^h-s)/M$, so that $w\ge1$ if and only if $s<2^h$.

Step 3. We apply Lemma~\ref{lem:order}(3) with $m=s-1$, $N=M$, $t=s$ and $e=h$; note that $2\le s\le2^{s-1}=M-1$. The congruence $2^h\equiv s\pmod M$ holds if and only if, for some $0\le l\le s-2$, either (i) $s=2^l$ and $h\equiv l\pmod{2(s-1)}$, or (ii) $s=M-2^l$ and $h\equiv s-1+l\pmod{2(s-1)}$.

Case (i). Since $s\ge2$, $l\ge1$, and $l\le s-2=2^l-2$ excludes $l=1$; so $l\ge2$. The congruence is $h\equiv l\pmod{2(2^l-1)}$ and the condition $s<2^h$ is $h>l$. This is case (1) of Theorem~\ref{thm:nonmembers} with $i=l\ge2$.

Case (ii). The condition is $2^{s-1}+1-s=2^l$. For $s\ge4$ it is impossible, because $2^{s-2}<2^{s-1}+1-s<2^{s-1}$: the left inequality is $s<2^{s-2}+1$ and the right one is $s>1$. For $s=2$ it gives $l=0$, and the congruence is $h\equiv1\pmod2$; the condition $s<2^h$ is $h\ge2$, so $h\ge3$ is odd. This is case (1) of Theorem~\ref{thm:nonmembers} with $i=1$. For $s=3$ it gives $l=1$, and the congruence is $h\equiv3\pmod4$; then $h\ge3$ and $s<2^h$ holds. This is case (2) of Theorem~\ref{thm:nonmembers}.

Step 4. By Steps 1--3, if the algorithm returns $a\notin\mathcal{A}$ at its first iteration, then $a=K+h-3$ is an exponent of Theorem~\ref{thm:nonmembers}(1) or~(2). Conversely, for the integers $s$, $h$ and $K$ of Theorem~\ref{thm:nonmembers}(1) or~(2), that theorem gives $2^{h-1}<K<2^h$, so $h=h(K)$, $K$ is the candidate of $a=K+h-3$, $w\ge1$ and~\eqref{eq:onefail} holds with $s\ge2$; by Step 1 the algorithm returns $a\notin\mathcal{A}$ at its first iteration.
\end{proof}

Consequently, every exponent $a$ that is not of the form $2^r+r-2$ and is not covered by Theorems~\ref{thm:members} and~\ref{thm:nonmembers} requires at least two iterations of Algorithm~\ref{alg:membership}.

The next proposition states in which sense these results contain the families of Nicolas~\cite{nicolas2005open} recalled in Section~\ref{sec:intro}.

\begin{Proposition}
\label{prop:nicolasfamilies}
\begin{enumerate}
\item The set $\{2^r+r-2:\ r\ge1\}$ is exactly the set of the exponents $a\ge0$ without candidate (Theorem~\ref{thm:leading}).
\item The set $\{a+(2^a-11)/3:\ a\ge3\text{ odd}\}$ is exactly the set of the exponents $K+h-3$ of Theorem~\ref{thm:members}(2) with $k=0$, that is $s=1$. The correspondence is $a=h+1$, where $h\ge2$ is even and $K=(2^{h+1}+1)/3$.
\item The set $\{a+(2^a-10)/3:\ a\ge4\text{ even}\}$ is exactly the set of the exponents $K+h-3$ of Theorem~\ref{thm:nonmembers}(1) with $i=1$, that is $s=2$. The correspondence is $a=h+1$, where $h\ge3$ is odd and $K=(2^{h+1}+2)/3$.
\end{enumerate}
\end{Proposition}
\begin{proof}
(1) This is the last statement of Theorem~\ref{thm:leading}. (2) For $k=0$ the hypotheses of Theorem~\ref{thm:members}(2) are $s=1$, $h\ge2$ and $h\equiv0\pmod2$, and $K=(2^{h+1}+1)/3$. Then $K+h-3=(h+1)+(2^{h+1}+1)/3-4=(h+1)+(2^{h+1}-11)/3$, and $h\mapsto a=h+1$ is a bijection from the even integers $h\ge2$ onto the odd integers $a\ge3$. (3) For $i=1$ the hypotheses of Theorem~\ref{thm:nonmembers}(1) are $s=2$, $h>1$ and $h\equiv1\pmod2$, and $K=(2^{h+1}+2)/3$. Then $K+h-3=(h+1)+(2^{h+1}+2)/3-4=(h+1)+(2^{h+1}-10)/3$, and $h\mapsto a=h+1$ is a bijection from the odd integers $h\ge3$ onto the even integers $a\ge4$.
\end{proof}

The two further remarks of~\cite{nicolas2005open}, that $c(2^r)$ is a power of $2$ when $r+2$ is a power of $2$ and that $c(2^r-1)$ is a power of $2$ when $r$ is a power of $2$, are Theorem~\ref{thm:members}(1) and Theorem~\ref{thm:symfamilies}(1) below.

\section{Counting functions}
\label{sec:counting}
\begin{Theorem}
\label{thm:counting}
As $x\to\infty$,
\[
A(x)\ge2\log_2x-O(\log\log x),\qquad B(x)\ge\Bigl(\frac54+\frac E2\Bigr)\log_2x-O(\log\log x),
\]
where $E=\sum_{i\ge1}1/(2^i-1)=1.6066951\ldots$, so that $\frac54+\frac E2=2.0533475\ldots$. More precisely, for every $x\ge16$ and $H=\lfloor\log_2x\rfloor-1$,
\[
A(x)\ge2H-\log_2H-3,\qquad B(x)\ge\Bigl(\frac54+\frac E2\Bigr)H-\log_2H-5.
\]
\end{Theorem}
\begin{proof}
Let $x\ge16$, $H=\lfloor\log_2x\rfloor-1\ge3$ and $\kappa=\lfloor\log_2H\rfloor$, so that $2^\kappa\le H<2^{\kappa+1}$.

Step 1 (the exponents are at most $x$). If $1\le h\le H$ and $2\le K\le2^h$, then $\beta(K)-3\le2^h+h-3\le x/2+\log_2x\le x$. All the exponents produced by Theorems~\ref{thm:members} and~\ref{thm:nonmembers} are of the form $\beta(K)-3$ with $2^{h-1}<K\le2^h$; we use them for $h\le H$ only. In the same way $2^r+r-2\le x$ for $1\le r\le H$.

Step 2 (the exponents are distinct). The map $\beta$ is injective (Theorem~\ref{thm:leading}(2)), so distinct values of $K$ give distinct exponents. For fixed $h$, the integer $K$ in~\eqref{eq:Kmember} and in~\eqref{eq:Knon} equals $2^h-(2^h-s)/(2^s+1)$ and $2^h-(2^h-s)/(2^{s-1}+1)$ respectively, and both are strictly increasing in $s$, so distinct values of $s$ in the same theorem give distinct values of $K$; integers $K$ with distinct $h$ lie in distinct intervals $(2^{h-1},2^h]$. An exponent in $\mathcal{A}$ and an exponent outside $\mathcal{A}$ are distinct, and the exponents $2^r+r-2$ are not of the form $\beta(K)-3$.

Step 3 (members). Theorem~\ref{thm:members}(1) gives the $H$ exponents $\beta(2^h)-3$, $1\le h\le H$, which are distinct from those of part (2) since there $K<2^h$. For $0\le k\le\kappa$, the integers $h=k+2^{k+1}t$ with $1\le t\le\lfloor(H-k)/2^{k+1}\rfloor$ satisfy the hypotheses of Theorem~\ref{thm:members}(2), because $h\ge k+2^{k+1}\ge k+2$, and $h\le H$; their number is at least $(H-k)/2^{k+1}-1$. We have $\sum_{k=0}^{\kappa}2^{-k-1}=1-2^{-\kappa-1}$ with $2^{-\kappa-1}H<1$, $\sum_{k\ge0}k/2^{k+1}=1$ and $\kappa+1\le\log_2H+1$, so
\[
\sum_{k=0}^{\kappa}\Bigl(\frac{H-k}{2^{k+1}}-1\Bigr)\ge H\bigl(1-2^{-\kappa-1}\bigr)-1-(\kappa+1)\ge H-\log_2H-3.
\]
Hence $A(x)\ge H+(H-\log_2H-3)=2H-\log_2H-3$.

Step 4 (non-members). Theorem~\ref{thm:leading} gives the $H$ exponents $2^r+r-2$, $1\le r\le H$. For $1\le i\le\kappa$, the integers $h=i+2(2^i-1)t$ with $1\le t\le\lfloor(H-i)/(2(2^i-1))\rfloor$ satisfy the hypotheses of Theorem~\ref{thm:nonmembers}(1) and $h\le H$; their number is at least $(H-i)/(2(2^i-1))-1$. Since $2(2^i-1)\ge2^i$, we have $\sum_{i>\kappa}1/(2(2^i-1))\le\sum_{i>\kappa}2^{-i}=2^{-\kappa}<2/H$ and $\sum_{i\ge1}i/(2(2^i-1))\le\sum_{i\ge1}i2^{-i}=2$; and $\sum_{i\ge1}1/(2(2^i-1))=E/2$. Therefore
\[
\sum_{i=1}^{\kappa}\Bigl(\frac{H-i}{2(2^i-1)}-1\Bigr)\ge\frac E2H-2-2-\kappa\ge\frac E2H-\log_2H-4.
\]
Theorem~\ref{thm:nonmembers}(2) gives one exponent for each integer $3\le h\le H$ with $h\equiv3\pmod4$; there are at least $H/4-1$ of them. Hence $B(x)\ge H+(\frac E2H-\log_2H-4)+(\frac H4-1)=(\frac54+\frac E2)H-\log_2H-5$.

Step 5 (the asymptotic form). Since $\log_2x-2<H\le\log_2x$, we have $\log_2H\le\log_2\log_2x$, and the two explicit bounds give the two asymptotic bounds.
\end{proof}

The next proposition counts the exponents of the three families of Nicolas~\cite{nicolas2005open} recalled in Section~\ref{sec:intro}, for comparison with Theorem~\ref{thm:counting} and with Theorem~\ref{thm:counting2} below.

\begin{Proposition}
\label{prop:nicolascount}
For $x\ge1$ let $A_{\mathrm{N}}(x)$ be the number of exponents at most $x$ of the form $a+(2^a-11)/3$ with $a\ge3$ odd, and let $B_{\mathrm{N}}(x)$ be the number of exponents at most $x$ of the form $2^r+r-2$ with $r\ge1$ or of the form $a+(2^a-10)/3$ with $a\ge4$ even. Then
\[
A_{\mathrm{N}}(x)=\frac12\log_2x+O(1),\qquad B_{\mathrm{N}}(x)=\frac32\log_2x+O(1).
\]
\end{Proposition}
\begin{proof}
For $a\ge3$ and $\delta\in\{10,11\}$ put $e_\delta(a)=a+(2^a-\delta)/3$. Then $e_\delta$ is strictly increasing in $a$, and $2^a/3-4<e_\delta(a)\le2^a$, the right inequality because $3a\le2^{a+1}+\delta$. Hence $e_\delta(a)\le x$ holds for every $a\le\log_2x$ and fails for every $a\ge\log_2(3x+12)$, and $\log_2(3x+12)=\log_2x+O(1)$. The number of odd integers, and the number of even integers, in an interval of length $L$ is $L/2+O(1)$; this gives $A_{\mathrm{N}}(x)=\frac12\log_2x+O(1)$ and the same count for the exponents $a+(2^a-10)/3$, $a\ge4$ even. In the same way $2^r+r-2$ is strictly increasing in $r$ and $2^{r-1}\le2^r+r-2\le2^{r+1}$ for $r\ge1$, so the number of $r\ge1$ with $2^r+r-2\le x$ is $\log_2x+O(1)$. Finally an exponent $2^r+r-2$ has no candidate and an exponent $a+(2^a-10)/3$, $a\ge4$ even, has a candidate (Theorems~\ref{thm:leading} and~\ref{thm:nonmembers}), so the two kinds of exponents counted by $B_{\mathrm{N}}(x)$ are distinct.
\end{proof}

Thus the families of Theorems~\ref{thm:leading}, \ref{thm:members} and~\ref{thm:nonmembers} raise the constants $\frac12$ and $\frac32$ of Proposition~\ref{prop:nicolascount} to $2$ and $\frac54+\frac E2=2.0533475\ldots$ (Theorem~\ref{thm:counting}).

\section{Successful states}
\label{sec:states}
For $J\ge1$ let
\[
S_J=\{w:\ 0\le w\le J-1,\ 2^{J+1}w\in\mathcal{E}_J\},\qquad N(J)=|S_J|,
\]
so that $S_J$ is the set of $w$ for which the state $(J,w)$ of Section~\ref{sec:recursion} is successful. By Theorems~\ref{thm:equiv} and~\ref{thm:leading}, an exponent $a$ with candidate $K$ and $h=h(K)$ belongs to $\mathcal{A}$ if and only if $2^h-K\in S_{K-1}$.

\begin{Proposition}
\label{prop:Ncount}
\begin{enumerate}
\item For $J\ge1$, $N(J)=\#\{T\subseteq\{1,\dots,J\}:\ \sum_{j\in T}j2^j\equiv0\pmod{2^{J+1}}\}$.
\item For $h\ge1$, the number of $a\in\mathcal{A}$ whose candidate $K$ lies in $(2^{h-1},2^h]$ equals $\#\{K\in(2^{h-1},2^h]:\ 2^h-K\in S_{K-1}\}$.
\end{enumerate}
\end{Proposition}
\begin{proof}
(1) By Lemma~\ref{lem:greedy}, the map $T\mapsto\sum_{j\in T}j2^j$ is injective on the subsets of $\{1,\dots,J\}$. If $\sum_{j\in T}j2^j\equiv0\pmod{2^{J+1}}$, the sum equals $2^{J+1}w$ with $w\ge0$, and $2^{J+1}w\le(J-1)2^{J+1}+2$ by Lemma~\ref{lem:sum}, so $w\le J-1$ and $w\in S_J$; conversely every $w\in S_J$ is obtained from exactly one $T$. (2) The map $K\mapsto\beta(K)-3$ is injective (Theorem~\ref{thm:leading}), and $\beta(K)-3\in\mathcal{A}$ if and only if $2^{h}-K\in S_{K-1}$.
\end{proof}

\begin{Proposition}
\label{prop:symmetry}
For every $J\ge1$, $w\in S_J$ if and only if $J-1-w\in S_J$.
\end{Proposition}
\begin{proof}
For $J=1$, $S_1=\{0\}$. Let $J\ge2$, $w\in S_J$, and let $T\subseteq\{1,\dots,J\}$ represent $V=2^{J+1}w$. Since $J+1\ge3$, $V\equiv0\pmod8$, and as in the proof of Theorem~\ref{thm:equiv}, $1\notin T$. By Lemma~\ref{lem:sum}, $\sum_{j=2}^{J}j2^j=(J-1)2^{J+1}$, so the set $\{2,\dots,J\}\setminus T$ represents $(J-1)2^{J+1}-2^{J+1}w=2^{J+1}(J-1-w)$, and $J-1-w\in S_J$. Applying this to $J-1-w$ gives the converse.
\end{proof}

\begin{Proposition}
\label{prop:Npairs}
For every $k\ge1$, $N(2k+1)=N(2k)$, and $4\mid N(J)$ for every $J\ge4$.
\end{Proposition}
\begin{proof}
Let $k\ge1$. For $T\subseteq\{1,\dots,2k+1\}$ put $U=T\setminus\{2k+1\}$ and $\sigma_U=\sum_{j\in U}j2^j$. Since $(2k+1)2^{2k+1}\equiv2^{2k+1}\pmod{2^{2k+2}}$, the condition $\sum_{j\in T}j2^j\equiv0\pmod{2^{2k+2}}$ is $\sigma_U\equiv-[2k+1\in T]\,2^{2k+1}\pmod{2^{2k+2}}$. If $\sigma_U\equiv0\pmod{2^{2k+1}}$, then $\sigma_U$ is congruent to $0$ or to $2^{2k+1}$ modulo $2^{2k+2}$, and exactly one of the two choices for $2k+1\in T$ satisfies the condition; otherwise none does. By Proposition~\ref{prop:Ncount}(1), $N(2k+1)=\#\{U\subseteq\{1,\dots,2k\}:\ \sigma_U\equiv0\pmod{2^{2k+1}}\}=N(2k)$.

Let $k\ge2$. Since $2k\cdot2^{2k}=k2^{2k+1}\equiv0\pmod{2^{2k+1}}$, the element $2k$ does not affect the condition of Proposition~\ref{prop:Ncount}(1) for $J=2k$, so $N(2k)=2Z$ with $Z=\#\{U\subseteq\{1,\dots,2k-1\}:\ \sigma_U\equiv0\pmod{2^{2k+1}}\}$. For such $U$, $1\notin U$, because $2k+1\ge5$ and $\sigma_U\equiv2\pmod8$ when $1\in U$. By Lemma~\ref{lem:sum}, $\sum_{j=2}^{2k-1}j2^j=(2k-2)2^{2k}=(k-1)2^{2k+1}\equiv0\pmod{2^{2k+1}}$, so $U\mapsto\{2,\dots,2k-1\}\setminus U$ maps the sets counted by $Z$ to themselves; it is an involution without fixed points because $\{2,\dots,2k-1\}\neq\emptyset$. Hence $Z$ is even and $4\mid N(2k)$; with $N(2k+1)=N(2k)$ this gives $4\mid N(J)$ for all $J\ge4$.
\end{proof}

The recursion of Theorem~\ref{thm:step} organizes all states into a forest. For a state $(J,w)$ with $w\ge1$ that does not fail, let $\Phi(J,w)=(J-s,\,2^sw+s-J-1)$, with $s$ as in Theorem~\ref{thm:step}; by that theorem, $\Phi(J,w)$ is a state. We call $(J,w)$ a \emph{root} if $w=0$ or if $(J,w)$ fails. The word forest has the following meaning. Consider the directed graph whose vertices are the states and whose edges are the pairs $((J,w),\Phi(J,w))$, one for each state $(J,w)$ that is not a root. Every vertex that is not a root has exactly one outgoing edge, the roots have none, and $\Phi$ lowers the first coordinate, so the graph has no cycle. Hence every connected component contains exactly one root and is a tree, in which every state $(J,w)$ is joined to the root by the path $(J,w),\Phi(J,w),\Phi(\Phi(J,w)),\dots$; we call this component the \emph{tree} of the root. We call the states $(J,w)$ with $\Phi(J,w)=(J',w')$ the \emph{children} of $(J',w')$, and $J$ the \emph{level} of the state $(J,w)$. For $J\ge1$ let $F(J)$ be the number of states $(J,w)$ that fail.

\begin{Theorem}
\label{thm:forest}
\begin{enumerate}
\item A state $(J,w)$ with $w\ge1$ fails if and only if $w=(J+1-\sigma)/2^{\sigma-1}$ for some integer $\sigma\ge2$ with $2^{\sigma-1}\mid J+1-\sigma$ and $J+1-\sigma\ge2^{\sigma-1}$. Distinct $\sigma$ give distinct $w$, so $F(J)$ is the number of such $\sigma$, and for every $L\ge1$,
\[
\sum_{J=1}^{L}F(J)=\sum_{\sigma=2}^{L}\Bigl\lfloor\frac{L+1-\sigma}{2^{\sigma-1}}\Bigr\rfloor.
\]
\item Let $(J',w')$ be a state and $m=v_2(J'+1+w')$. The states $(J,w)$ with $w\ge1$ that do not fail and satisfy $\Phi(J,w)=(J',w')$ are exactly the $m$ states $\bigl(J'+\sigma,\,(J'+1+w')/2^{\sigma}\bigr)$, $1\le\sigma\le m$.
\item The map $\Phi$ makes the set of states a forest whose roots are the states $(J,0)$, $J\ge1$, and the failing states; a state is successful if and only if the root of its tree is a state $(J,0)$. For every $J\ge2$,
\[
N(J)=1+\sum_{\sigma=1}^{J-1}\#\bigl\{w'\in S_{J-\sigma}:\ 2^{\sigma}\mid J-\sigma+1+w'\bigr\},\qquad J=1+F(J)+\sum_{\sigma=1}^{J-1}\#\bigl\{0\le w'\le J-\sigma-1:\ 2^{\sigma}\mid J-\sigma+1+w'\bigr\}.
\]
\item The initial states $(K-1,2^h-K)$, $K\in(2^{h-1},2^h]$, are exactly the states $(J,w)$ with $J+1+w=2^h$.
\end{enumerate}
\end{Theorem}
\begin{proof}
(1) By Lemma~\ref{lem:least}(3), a state $(J,w)$ with $w\ge1$ fails if and only if $2^{\sigma-1}w+\sigma=J+1$ for some integer $\sigma\ge2$, that is, if and only if $w=(J+1-\sigma)/2^{\sigma-1}$ for some $\sigma\ge2$; the condition that $w$ is an integer at least $1$ is the condition that $2^{\sigma-1}$ divides $J+1-\sigma$ and $J+1-\sigma\ge2^{\sigma-1}$. Conversely, for such a $\sigma$ the integer $w=(J+1-\sigma)/2^{\sigma-1}$ satisfies $1\le w\le(J-1)/2\le J-1$, because $\sigma\ge2$; so $(J,w)$ is a state with $w\ge1$, and it fails. The quotient $(J+1-\sigma)/2^{\sigma-1}$ is strictly decreasing in $\sigma$ on the range where it is positive, so distinct $\sigma$ give distinct $w$, and $F(J)$ is the number of admissible $\sigma$. Finally, for fixed $\sigma\ge2$, the integers $J\le L$ with $J+1-\sigma=2^{\sigma-1}t$ for some integer $t\ge1$ correspond to the integers $1\le t\le(L+1-\sigma)/2^{\sigma-1}$; their number is $\lfloor(L+1-\sigma)/2^{\sigma-1}\rfloor$ when $\sigma\le L$, and there are none when $\sigma>L$. Summing over $\sigma$ gives the formula.

(2) Put $u=J'+1+w'$, so that $m=v_2(u)$. Since $0\le w'\le J'-1$,
\begin{equation}
\label{eq:urange}
J'+1\le u\le2J'.
\end{equation}

Step 1 (every preimage has the stated form). Let $(J,w)$ be a state with $w\ge1$ that does not fail, with $\Phi(J,w)=(J',w')$, and let $s$ be its integer of Theorem~\ref{thm:step}. By the definition of $\Phi$, $J'=J-s$ and $w'=2^sw+s-J-1$. Hence $2^sw=w'+J+1-s=w'+J'+1=u$. So $2^s$ divides $u$, which gives $1\le s\le m$, and $J=J'+s$, $w=u/2^s$.

Step 2 (the stated pairs are states). Let $1\le\sigma\le m$, $J=J'+\sigma$ and $w=u/2^\sigma$. Then $w$ is an integer, and $w\ge1$ because $u\ge1$. By~\eqref{eq:urange}, $w\le u/2\le J'=J-\sigma\le J-1$. So $(J,w)$ is a state with $w\ge1$.

Step 3 (the integer $s$ of the state $(J,w)$ of Step 2 is $\sigma$). We have $2^\sigma w+\sigma=u+\sigma=J'+1+w'+\sigma=J+1+w'\ge J+1$. By~\eqref{eq:urange}, $2^{\sigma-1}w+\sigma-1=u/2+\sigma-1\le J'+\sigma-1=J-1\le J$. By Lemma~\ref{lem:least}(1), $s=\sigma$.

Step 4 (the state $(J,w)$ of Step 2 does not fail). By~\eqref{eq:urange}, $2^{s-1}w+s=u/2+\sigma\le J'+\sigma=J<J+1$.

Step 5 (its image is $(J',w')$). By Steps 3 and 4, $\Phi(J,w)=(J-\sigma,\,2^\sigma w+\sigma-J-1)=(J',\,u-J'-1)=(J',w')$.

Step 6 (count). The $m$ states of Step 2 have distinct first coordinates $J'+\sigma$, so they are distinct; by Step 1 there are no other preimages.

(3) $\Phi$ decreases $J$, so the orbit of every state ends at a root after finitely many steps, and every state that is not a root has exactly one image; this is a forest with the stated roots. By Theorem~\ref{thm:step}, a state is successful if and only if its orbit ends at a state $(J,0)$. The states of level $J$ are $(J,0)$, the $F(J)$ failing states, and the states $(J,w)$ with $w\ge1$ that do not fail; by part (2), the latter correspond bijectively to the pairs $(\sigma,w')$ with $1\le\sigma\le J-1$, $(J-\sigma,w')$ a state and $2^\sigma\mid J-\sigma+1+w'$, through $(J,w)\mapsto(s,\Phi(J,w))$. Such a state is successful if and only if $w'\in S_{J-\sigma}$. Counting the successful states and all states of level $J$ gives the two identities.

(4) If $J=K-1$ and $w=2^h-K$, then $J+1+w=2^h$. Conversely, if $J+1+w=2^h$ with $0\le w\le J-1$, put $K=J+1$; then $K=2^h-w\le2^h$ and $2^h\le2J<2K$, so $K\in(2^{h-1},2^h]$ and $w=2^h-K$.
\end{proof}

By Theorem~\ref{thm:forest}(1), the number of failing states up to level $L$ is at most $\sum_{\sigma\ge2}L/2^{\sigma-1}=L$, and there is exactly one root $(J,0)$ at each level. By Theorem~\ref{thm:forest}(2), the number of children of a state $(J',w')$ is $v_2(J'+1+w')$. Consequently, by parts (3) and (4), an exponent $a$ with candidate $K$ belongs to $\mathcal{A}$ if and only if the state $(K-1,2^{h(K)}-K)$, the unique state of level $K-1$ with $J+1+w$ a power of $2$, lies in the tree of a root $(J,0)$.

\begin{Proposition}
\label{prop:roots}
Let $(J,w)$ be a successful state with $w\ge1$, and let $T\subseteq\{1,\dots,J\}$ be the set representing $2^{J+1}w$. Then $1\notin T$, and the root of the tree of $(J,w)$ is $(\min T-1,0)$. For every $J\ge2$, exactly $N(J)/2$ of the successful states of level $J$ lie in the tree of the root $(1,0)$; in particular $N(J)$ is even.
\end{Proposition}
\begin{proof}
Since $J+1\ge3$, $2^{J+1}w\equiv0\pmod8$, so $1\notin T$, as in the proof of Theorem~\ref{thm:equiv}. By the proof of Theorem~\ref{thm:step} and Lemma~\ref{lem:greedy}, if $j=\max T$ then $\Phi(J,w)=(j-1,w')$, where $T\setminus\{j\}$ represents $2^{j}w'$. Applying this repeatedly removes the elements of $T$ from the largest to the smallest; when the smallest element $\min T$ is removed, the remaining set is empty, the state reached is $(\min T-1,0)$, and $\min T-1\ge1$. Hence the root is $(\min T-1,0)$. Now let $J\ge2$. The successful state $(J,0)$ is represented by $T=\emptyset$ and is its own root, different from $(1,0)$. A successful state of level $J$ therefore lies in the tree of $(1,0)$ if and only if its representing set $T$ satisfies $\min T=2$, that is $2\in T$, since $1\notin T$. The map $T\mapsto\{2,\dots,J\}\setminus T$ of the proof of Proposition~\ref{prop:symmetry} is a bijection of the set of representing sets of the states in $S_J$ onto itself which exchanges the sets containing $2$ and the sets not containing $2$. Hence exactly half of the $N(J)$ successful states have $2\in T$.
\end{proof}

The sets $S_J$ can also be built from the smallest elements of $T$ upwards.

\begin{Theorem}
\label{thm:bottomup}
We have $S_1=\{0\}$, and for every $J\ge2$:
\begin{enumerate}
\item if $J$ is odd, $S_J=\{c/2:\ c\in S_{J-1},\ c\text{ even}\}\cup\{(c+J)/2:\ c\in S_{J-1},\ c\text{ odd}\}$, and $c\mapsto w$ is a bijection from $S_{J-1}$ onto $S_J$;
\item if $J$ is even, $S_J=\{c/2:\ c\in S_{J-1},\ c\text{ even}\}\cup\{c/2+J/2:\ c\in S_{J-1},\ c\text{ even}\}$, and the two sets are disjoint.
\end{enumerate}
Consequently, $N(J)=N(J-1)$ for odd $J$, $N(J)=2\,\#\{c\in S_{J-1}:\ c\text{ even}\}$ for even $J$, and for even $J$ and $0\le w<J/2$, $w\in S_J$ if and only if $w+J/2\in S_J$.
\end{Theorem}
\begin{proof}
$S_1=\{0\}$ because $\mathcal{E}_1=\{0,2\}$ and $4\nmid2$. Let $J\ge2$. By Proposition~\ref{prop:Ncount}(1) and its proof, $w\in S_J$ if and only if $2^{J+1}w=\sum_{j\in T}j2^j$ for a set $T\subseteq\{1,\dots,J\}$, which is then unique. Write $x=1$ if $J\in T$ and $x=0$ otherwise, and $U=T\setminus\{J\}$. If $w\in S_J$, then $\sum_{j\in U}j2^j=2^{J+1}w-xJ2^J\equiv0\pmod{2^J}$, so $c=2^{-J}\sum_{j\in U}j2^j\in S_{J-1}$ and
\[
w=\frac{c+xJ}{2}.
\]
Conversely, if $c\in S_{J-1}$, $x\in\{0,1\}$ and $c+xJ$ is even, then $U\cup\{J\}$ (if $x=1$) or $U$ (if $x=0$), where $U$ represents $2^Jc$, represents $2^{J+1}(c+xJ)/2$, so $(c+xJ)/2\in S_J$. If $J$ is odd, $c+xJ$ is even exactly for $x\equiv c\pmod2$, which gives (1); the map $c\mapsto w$ is injective because $w$ determines $T$, hence $U$ and $c$. If $J$ is even, $c+xJ$ is even exactly when $c$ is even, with both $x=0$ and $x=1$, which gives (2); since $c\le J-2$, $c/2<J/2\le c'/2+J/2$ for all even $c,c'\in S_{J-1}$, so the two sets are disjoint. The consequences follow at once: for even $J$, $S_J=B\cup(B+J/2)$ with $B=\{c/2:\ c\in S_{J-1},\ c\text{ even}\}\subseteq[0,J/2)$.
\end{proof}

Theorem~\ref{thm:bottomup} gives a second proof of the equality $N(2k+1)=N(2k)$ of Proposition~\ref{prop:Npairs}. In terms of Theorem~\ref{thm:bottomup}, an exponent $a$ with candidate $K$ belongs to $\mathcal{A}$ if and only if $2^{h(K)}-K\in S_{K-1}$, where the sets $S_J$ are obtained from $S_1=\{0\}$ by the maps $c\mapsto c/2$ and $c\mapsto(c+J)/2$ of parts (1) and (2).

The symmetry of Proposition~\ref{prop:symmetry} transports the states decided by one step of the recursion to further initial states. The first family below is the formula $c(2^k-1)=k2^{k-1}$ of~\cite{nicolas2005open} at $k=2^r$.

\begin{Theorem}
\label{thm:symfamilies}
\begin{enumerate}
\item For every $r\ge0$, $c(2^{2^r}-1)=2^{2^r+r-1}$; the candidate of the exponent $2^r+r-1$ is $K=2^r+1$.
\item Let $i\ge1$, $\sigma=2^{i-1}+1$, and let $h\ge\sigma+2$ with $h\equiv i\pmod{\sigma+1}$. Then $w=(2^h-2\sigma+2)/(2^{\sigma+1}-1)$ is an even positive integer, $K=2^{h-1}+1+w/2$ satisfies $2^{h-1}+1<K<2^h$, and $K+h-3\in\mathcal{A}$.
\item Let $i\ge2$, $\sigma=2^{i-1}+1$, and let $h\ge\sigma+1$ with $h\equiv i\pmod{\sigma}$. Then $w=(2^h-2\sigma+2)/(2^{\sigma}-1)$ is an even positive integer, $K=2^{h-1}+1+w/2$ satisfies $2^{h-1}+1<K<2^h$, and $K+h-3\notin\mathcal{A}$.
\end{enumerate}
\end{Theorem}
\begin{proof}
(1) By the proof of Lemma~\ref{lem:cformula}, $c(2^k-1)=k2^{k-1}$; take $k=2^r$. Then $\mathcal{B}(2^k-1)+2=\{2,\dots,k+1\}$, whose largest element is $K=2^r+1$.

(2) Put $M=2^{\sigma+1}-1$. Since $2^{\sigma+1}\equiv1\pmod M$ and $h\equiv i\pmod{\sigma+1}$, $2^h\equiv2^i=2\sigma-2\pmod M$, so $w$ is an integer; and $w\ge1$ because $2^h\ge2^{\sigma+2}=2M+2>M+2\sigma-2$. Put $J'=2^\sigma w-1\ge1$ and $J=J'+\sigma$. Since $v_2(J'+1)\ge\sigma$, Theorem~\ref{thm:forest}(2) shows that $(J,w)$ is a state that does not fail, with $\Phi(J,w)=(J',0)$; hence $w\in S_J$, and $J-1-w\in S_J$ by Proposition~\ref{prop:symmetry}. Moreover $2J-w=2^{\sigma+1}w+2\sigma-2-w=Mw+2\sigma-2=2^h$, so $w$ is even and, with $K=J+1$, $K=2^{h-1}+1+w/2$ and $2^h-K=J-1-w\in S_{K-1}$. Since $w\ge2$ and $w<2^h-2$, $2^{h-1}+1<K<2^h$, so $h=h(K)$, and Theorem~\ref{thm:leading} gives $K+h-3\in\mathcal{A}$.

(3) Put $M'=2^{\sigma}-1$. As in (2), $2^h\equiv2^i=2\sigma-2\pmod{M'}$, so $w$ is an integer, and $w\ge1$ because $2^h\ge2^{\sigma+1}=2M'+2\ge M'+2\sigma-2$ for $\sigma\ge3$. Put $J=2^{\sigma-1}w+\sigma-1$. Then $J+1-\sigma=2^{\sigma-1}w\ge2^{\sigma-1}$ and $w=(J+1-\sigma)/2^{\sigma-1}$, so the state $(J,w)$ fails by Theorem~\ref{thm:forest}(1), and $w\notin S_J$; by Proposition~\ref{prop:symmetry}, $J-1-w\notin S_J$. Moreover $2J-w=2^\sigma w+2\sigma-2-w=M'w+2\sigma-2=2^h$, and the conclusion follows as in (2).
\end{proof}

\begin{Theorem}
\label{thm:counting2}
As $x\to\infty$,
\[
A(x)\ge(3+C_1)\log_2x-O(\log\log x),\qquad B(x)\ge\Bigl(\frac54+\frac E2+C_2\Bigr)\log_2x-O(\log\log x),
\]
where $C_1=\sum_{k\ge0}1/(2^k+2)=0.9655832\ldots$, $C_2=\sum_{k\ge1}1/(2^k+1)=0.7644997\ldots$ and $E$ is as in Theorem~\ref{thm:counting}; thus $3+C_1=3.9655832\ldots$ and $\frac54+\frac E2+C_2=2.8178473\ldots$. More precisely, for every $x\ge16$ and $H=\lfloor\log_2x\rfloor-1$,
\[
A(x)\ge(3+C_1)H-3\log_2H-10,\qquad B(x)\ge\Bigl(\frac54+\frac E2+C_2\Bigr)H-3\log_2H-9.
\]
\end{Theorem}
\begin{proof}
We keep the notation $H=\lfloor\log_2x\rfloor-1$ of the proof of Theorem~\ref{thm:counting}, whose families we use together with those of Theorem~\ref{thm:symfamilies}. All the exponents are of the form $\beta(K)-3$ with $K\le2^h$, $h\le H$, hence at most $x$, and distinct values of $K$ give distinct exponents. For $h\ge4$, the integers $K$ of Theorem~\ref{thm:symfamilies}(2) and~(3) satisfy $K=2^{h-1}+1+w/2$ with $w\le2^h/7$, hence $K<\frac23\,2^h$ because $2^{h-1}(\frac13-\frac17)>1$; the integers $K$ of Theorems~\ref{thm:members}(2) and~\ref{thm:nonmembers} satisfy $K>2^h-2^h/3=\frac23\,2^h$, since there the denominators $2^s+1$ and $2^{s-1}+1$ are at least $3$. In Theorem~\ref{thm:symfamilies}(2) and~(3), $w/2$ is strictly decreasing in $\sigma$, and $K>2^{h-1}+1$; and for $h\ge3$ the integer $2^{h-1}+1$ of Theorem~\ref{thm:symfamilies}(1) differs from $2^h$ and from the integers of Theorem~\ref{thm:members}(2), which exceed $\frac23\,2^h$. Finally, an exponent in $\mathcal{A}$ and an exponent outside $\mathcal{A}$ are distinct. Hence, for $h\ge4$, the integers $K$ produced in the block $(2^{h-1},2^h]$ by the families of members are distinct, and so are those produced by the families of non-members. In the two counts below we use that, for integers $q\ge1$ and $n_0$, the number of integers $h\in[n_0,H]$ in a given residue class modulo $q$ is at least $(H-n_0+1)/q-1$, and that $2^{\kappa+1}>H$ for $\kappa=\lfloor\log_2H\rfloor$.

Members. The proof of Theorem~\ref{thm:counting} gives at least $2H-\log_2H-3$ exponents. Theorem~\ref{thm:symfamilies}(1) gives the exponent $2^r+r-1$, whose candidate is $K=2^r+1=2^{h-1}+1$ with $h=r+1$, for each $4\le h\le H$; these are $H-3$ exponents. Theorem~\ref{thm:symfamilies}(2) gives, for each $1\le i\le\kappa$ and $\sigma=2^{i-1}+1$, one exponent for each integer $h\in[\sigma+2,H]$ with $h\equiv i\pmod{\sigma+1}$, and $\sigma+2\ge4$; the number of these $h$ is at least $(H-\sigma-1)/(\sigma+1)-1=H/(\sigma+1)-2$. Since $\sigma+1=2^{i-1}+2$ and $\sum_{i\ge1}1/(2^{i-1}+2)=C_1$,
\[
\sum_{i=1}^{\kappa}\Bigl(\frac{H}{2^{i-1}+2}-2\Bigr)=C_1H-H\sum_{i>\kappa}\frac{1}{2^{i-1}+2}-2\kappa\ge C_1H-4-2\log_2H,
\]
because $\sum_{i>\kappa}1/(2^{i-1}+2)\le\sum_{i>\kappa}2^{1-i}=2^{1-\kappa}<4/H$. Adding the three contributions,
\[
A(x)\ge(2H-\log_2H-3)+(H-3)+(C_1H-4-2\log_2H)=(3+C_1)H-3\log_2H-10.
\]

Non-members. The proof of Theorem~\ref{thm:counting} gives at least $(\frac54+\frac E2)H-\log_2H-5$ exponents. Theorem~\ref{thm:symfamilies}(3) gives, for each $2\le i\le\kappa$ and $\sigma=2^{i-1}+1$, one exponent for each integer $h\in[\sigma+1,H]$ with $h\equiv i\pmod\sigma$, and $\sigma+1\ge4$; the number of these $h$ is at least $(H-\sigma)/\sigma-1=H/\sigma-2$. Since $\sum_{i\ge2}1/(2^{i-1}+1)=\sum_{k\ge1}1/(2^k+1)=C_2$ and $\sum_{i>\kappa}1/(2^{i-1}+1)\le2^{1-\kappa}<4/H$,
\[
\sum_{i=2}^{\kappa}\Bigl(\frac{H}{2^{i-1}+1}-2\Bigr)\ge C_2H-4-2\log_2H.
\]
Hence $B(x)\ge(\frac54+\frac E2+C_2)H-3\log_2H-9$. Since $H\ge\log_2x-2$ and $\log_2H\le\log_2\log_2x$, the asymptotic bounds follow.

In these bounds, the term $1$ of $3+C_1$ comes from Theorem~\ref{thm:symfamilies}(1), and the terms $C_1$ and $C_2$ come from Theorem~\ref{thm:symfamilies}(2) and~(3), that is, from the images under the symmetry $w\mapsto J-1-w$ of Proposition~\ref{prop:symmetry} of the states $(J,w)$ that reach a state $(J',0)$ in one step and of the failing states, respectively.
\end{proof}

\section{The analogue for an arbitrary prime}
\label{sec:primes}
Let $p$ be a prime and $v_p$ the $p$-adic valuation. Put
\[
c_p(n)=\sum_{k=1}^{n}p^{v_p(k)},\qquad \mathcal{A}_p=\{a\ge0:\ p^a\in c_p(\mathbb{N})\},\qquad A_p(x)=\#\{a\in\mathcal{A}_p:\ a\le x\},
\]
and $B_p(x)=\#\{a\in\mathbb{Z}\cap[0,x]:\ a\notin\mathcal{A}_p\}$, so that $c_2=c$, $\mathcal{A}_2=\mathcal{A}$, $A_2=A$ and $B_2=B$. The interpretation of $c$ recalled in Section~\ref{sec:intro} extends to every prime.

\begin{Proposition}
\label{prop:Fp}
For every $n\ge1$, $c_p(n)$ is the exponent of $1-X$ in the factorization of $(1-X)(1-X^2)\cdots(1-X^n)$ into irreducible factors over $\mathbb{F}_p[X]$.
\end{Proposition}
\begin{proof}
Write $k=p^vk'$ with $p\nmid k'$. In characteristic $p$, $1-X^k=(1-X^{k'})^{p^v}$, and $1-X^{k'}=(1-X)(1+X+\dots+X^{k'-1})$, where the second factor takes the value $k'\neq0$ at $X=1$; hence $1-X$ divides $1-X^k$ exactly $p^v=p^{v_p(k)}$ times, and the exponents add up over $k\le n$.
\end{proof}

\begin{Lemma}
\label{lem:cp}
\begin{enumerate}
\item For every $n\ge1$, $c_p(pn)=p\,c_p(n)+(p-1)n$.
\item For every $m\ge0$, $c_p(p^m-1)=m(p-1)p^{m-1}$ and $c_p(p^m)=p^{m-1}\bigl((p-1)m+p\bigr)$.
\item If $n=\sum_{i\ge0}d_ip^i$ is the expansion of $n$ in base $p$, then $c_p(n)=\sum_{i\ge0}d_i\,p^{i-1}\bigl((p-1)i+p\bigr)$.
\end{enumerate}
\end{Lemma}
\begin{proof}
(1) Among $k\le pn$, the $(p-1)n$ integers prime to $p$ contribute $1$ each, and $k=pk_1$ with $k_1\le n$ contributes $p\cdot p^{v_p(k_1)}$. (2) For $0\le v\le m-1$, exactly $(p-1)p^{m-1-v}$ integers $k\in[1,p^m-1]$ have $v_p(k)=v$, which gives $c_p(p^m-1)$, and $c_p(p^m)=c_p(p^m-1)+p^m$. (3) Let $m\ge0$, $1\le d\le p-1$ and $0\le s<p^m$. For $0\le t\le d-1$ and $1\le k\le p^m-1$, $v_p(tp^m+k)=v_p(k)$, and $v_p(tp^m)=m$ for $1\le t\le d$; hence $c_p(dp^m+s)=d\bigl(c_p(p^m-1)+p^m\bigr)+c_p(s)=d\,c_p(p^m)+c_p(s)$, with $c_p(0)=0$. Induction on the number of nonzero digits and (2) give (3).
\end{proof}

For $p=2$, part (1) is the recurrence $c(2n)=2c(n)+n$ of~\cite{nicolas2005open}, and part (3) is Lemma~\ref{lem:cformula}. Put $t_i=p\,c_p(p^i)=p^i\bigl((p-1)i+p\bigr)$ for $i\ge0$, and let $\mathcal{E}^{(p)}_K$ be the set of sums $\sum_{0\le i<K}d_it_i$ with $0\le d_i\le p-1$.

\begin{Theorem}
\label{thm:primes}
\begin{enumerate}
\item For $a\ge0$, $a\in\mathcal{A}_p$ if and only if $p^{a+1}=\sum_{i\ge0}d_it_i$ with $0\le d_i\le p-1$, not all zero; then $n=\sum_id_ip^i$ satisfies $c_p(n)=p^a$.
\item For every $m\ge0$, $\sum_{0\le i<m}(p-1)t_i=m(p-1)p^m<t_m$. Hence a representation $V=\sum_id_it_i$ with digits $0\le d_i\le p-1$ is unique, and its largest index $K$ with $d_K\neq0$ satisfies $d_K=\lfloor V/t_K\rfloor$.
\item For $K\ge0$ let $g(K)$ be the least integer $g\ge1$ with $p^g\ge(p-1)(K+1)+1$. If $p^{b}=\sum_id_it_i$ has largest index $K$, then $b=K+g(K)$ and $d_K=\lfloor p^{g(K)}/((p-1)K+p)\rfloor\in[1,p-1]$. The map $K\mapsto K+g(K)$ is strictly increasing on $\{0,1,2,\dots\}$, and the integers $b\ge1$ outside its image are exactly $b=(p^g-1)/(p-1)+g$, $g\ge1$. Consequently, $a\notin\mathcal{A}_p$ for $a=(p^g-1)/(p-1)+g-1$, $g\ge1$, and every other $a\ge0$ has a unique candidate $K$ with $K+g(K)=a+1$.
\end{enumerate}
\end{Theorem}
\begin{proof}
(1) By Lemma~\ref{lem:cp}(3), $p\,c_p(n)=\sum_id_it_i$, and every digit vector with digits in $[0,p-1]$, not all zero, is the expansion of a unique $n\ge1$.

(2) By Lemma~\ref{lem:cp}(2), $\sum_{i<m}(p-1)t_i=p\,c_p(p^m-1)=m(p-1)p^m<p^m((p-1)m+p)=t_m$. If $K$ is the largest index with $d_K\neq0$, then $0\le V-d_Kt_K\le\sum_{i<K}(p-1)t_i<t_K$, so $d_K=\lfloor V/t_K\rfloor$; uniqueness follows by induction.

(3) Put $u=(p-1)(K+1)$ and $\gamma=b-K$. From $t_K\le p^b\le\sum_{i\le K}(p-1)t_i=(K+1)(p-1)p^{K+1}$ we get $u+1=(p-1)K+p\le p^\gamma\le pu$. The interval $[u+1,pu]$ contains exactly one power of $p$: if $g$ is least with $p^g\ge u+1$, then $g\ge1$ because $u+1\ge p$, and $p^{g-1}\le u$, so $p^g\le pu$; and $p^{g+1}>pu$. Hence $\gamma=g(K)$. Since $p^{g(K)}\le pu<p((p-1)K+p)$ and $p^{g(K)}\ge(p-1)K+p$, part (2) gives $1\le d_K\le p-1$. Next, $u$ increases by $p-1$ when $K$ increases by $1$, so $g(K+1)-g(K)\in\{0,1\}$, and $g(K+1)=g(K)+1$ exactly when $p^{g(K)}<(p-1)(K+2)+1$, that is $p^{g(K)}-1\in[u,u+p-2]$. Both $p^{g}-1$ and $u$ are multiples of $p-1$, so this means $p^{g(K)}-1=u$, that is $K+1=(p^{g}-1)/(p-1)$ with $g=g(K)$. Hence $K\mapsto K+g(K)$ increases by $1$ at each step except from $K=(p^g-1)/(p-1)-1$, where $g(K)=g$, to $K+1$, where it increases by $2$ and skips $b=K+g+1=(p^g-1)/(p-1)+g$; every $g\ge1$ occurs, and $0+g(0)=1$. The last statement follows from (1) with $b=a+1$.
\end{proof}

For $p=2$, the change of index $j=i+2$ turns $t_i$ into $j2^j/4$; the candidate of Theorem~\ref{thm:primes} is the candidate of Theorem~\ref{thm:leading} minus $2$, and the excluded exponents are $2^g+g-2$. The recursion of Theorem~\ref{thm:step} extends to every prime as follows. A \emph{$p$-state} is a pair $(K,w)$ of integers with $K\ge0$ and $0\le w\le(p-1)K$; it is \emph{successful} if $p^Kw\in\mathcal{E}^{(p)}_K$.

\begin{Theorem}
\label{thm:primestep}
\begin{enumerate}
\item Let $a\ge0$ have the candidate $K$, put $g=a+1-K$, $u=(p-1)K+p$, $d=\lfloor p^g/u\rfloor$ and $w_0=p^g-du$. Then $a\in\mathcal{A}_p$ if and only if $w_0\le(p-1)K$ and the $p$-state $(K,w_0)$ is successful.
\item A $p$-state $(K,0)$ is successful. Let $(K,w)$ be a $p$-state with $w\ge1$, so $K\ge1$; let $s$ be the least integer $\sigma\ge1$ with $p^\sigma w\ge(p-1)(K-\sigma)+p$, put $i=K-s$, $u_i=(p-1)i+p$, $d=\lfloor p^sw/u_i\rfloor$ and $w'=p^sw-du_i$. Then $1\le s\le K$, and $(K,w)$ is successful if and only if $d\le p-1$, $w'\le(p-1)i$, and the $p$-state $(i,w')$ is successful.
\end{enumerate}
\end{Theorem}
\begin{proof}
(1) By Theorem~\ref{thm:primes}, $a\in\mathcal{A}_p$ if and only if $p^{a+1}=dt_K+R$ with $R\in\mathcal{E}^{(p)}_K$, where $d=\lfloor p^{a+1}/t_K\rfloor$; here $R=p^K(p^g-du)=p^Kw_0$, and $R\le\max\mathcal{E}^{(p)}_K=(p-1)Kp^K$ means $w_0\le(p-1)K$.

(2) Let $V=p^Kw\ge1$. For $0\le i'<K$, $t_{i'}\le V$ is equivalent to $(p-1)i'+p\le p^{K-i'}w$, so $i=K-s$ is the largest index below $K$ with $t_i\le V$; $s\le K$ because $p^Kw\ge p$. By Theorem~\ref{thm:primes}(2), a representation of $V$ in $\mathcal{E}^{(p)}_K$ has largest index $i$ and digit $\lfloor V/t_i\rfloor=d$: indeed its largest index $m$ satisfies $t_m\le V$, so $m\le i$, and $m<i$ is impossible because $V\le\sum_{i'\le m}(p-1)t_{i'}<t_{m+1}\le t_i\le V$. Hence $V\in\mathcal{E}^{(p)}_K$ if and only if $d\le p-1$ and $V-dt_i=p^iw'\in\mathcal{E}^{(p)}_i$; the latter requires $p^iw'\le(p-1)ip^i$, that is $w'\le(p-1)i$.
\end{proof}

Since $s\ge1$, the index decreases at each step, so the recursion ends after at most $K$ steps; by the minimality of $s$, $p^{s-1}w<(p-1)(i+1)+p$, so all the integers involved are $O(pK)$. For an odd prime, the condition $w_0\le(p-1)K$ in part (1) can fail, which never happens for $p=2$; this gives a family of non-members with no analogue for $p=2$.

\begin{Theorem}
\label{thm:primefamilies}
Let $p$ be a prime.
\begin{enumerate}
\item For every $g\ge1$, $K=(p^g-p)/(p-1)$ satisfies $c_p(p^K)=p^{K+g-1}$; thus $K+g-1\in\mathcal{A}_p$.
\item If $p$ is odd, then $c_p(p^m-1)$ is not a power of $p$ for any $m\ge1$.
\item If $p$ is odd and $g\ge2$ is even, then $K=(p^g-2p+1)/(2(p-1))$ is a nonnegative integer with candidate exponent $K+g-1$, and $K+g-1\notin\mathcal{A}_p$.
\end{enumerate}
Consequently, for every odd prime $p$, $A_p(x)\ge\log_px-O(1)$ and $B_p(x)\ge\frac32\log_px-O(1)$.
\end{Theorem}
\begin{proof}
(1) $(p-1)K+p=p^g$, so $c_p(p^K)=p^{K-1}p^g$ by Lemma~\ref{lem:cp}(2). (2) $c_p(p^m-1)=m(p-1)p^{m-1}$, and $m(p-1)$ is not a power of $p$ because $p-1\ge2$ divides it and is prime to $p$. (3) Since $p^2-1=(p-1)(p+1)$ and $p+1$ is even, $p^2\equiv1\pmod{2(p-1)}$, so $p^g\equiv1$ and $p^g-2p+1\equiv2-2p\equiv0\pmod{2(p-1)}$; and $p^g\ge p^2>2p-1$, so $K\ge0$. Put $u=(p-1)K+p=(p^g+1)/2$. Then $u=(p-1)(K+1)+1\le p^g$ and $p^g\le p(u-1)=p(p^g-1)/2$ because $p\ge3$, so $g(K)=g$ by the proof of Theorem~\ref{thm:primes}(3), and $K+g-1$ has candidate $K$. Moreover $d=\lfloor p^g/u\rfloor=\lfloor2p^g/(p^g+1)\rfloor=1$ and $w_0=p^g-u=u-1=(p-1)K+p-1>(p-1)K$, so $K+g-1\notin\mathcal{A}_p$ by Theorem~\ref{thm:primestep}(1).

For the counting statement, the exponents of (1), of (3) and of Theorem~\ref{thm:primes}(3) are at most $p^{g}/(p-1)+g$ for the corresponding $g$, so those with $g\le\log_px-1$ are at most $x$ for large $x$; there are $\log_px-O(1)$ values of $g$ in (1) and in Theorem~\ref{thm:primes}(3), and $\frac12\log_px-O(1)$ even values in (3). Members and non-members are distinct, the exponents of Theorem~\ref{thm:primes}(3) have no candidate, and distinct $g$ give distinct $K$ and hence, by Theorem~\ref{thm:primes}(3), distinct exponents.
\end{proof}

For $p=3$, Theorem~\ref{thm:primefamilies} gives $c_3(27)=81$, so $4\in\mathcal{A}_3$, and $2\notin\mathcal{A}_3$; Theorem~\ref{thm:primes}(3) gives $1\notin\mathcal{A}_3$; and $c_3(13)=c_3(1)+c_3(3)+c_3(9)=1+5+21=27$, so $3\in\mathcal{A}_3$.

The exponents rejected by the condition $w_0\le(p-1)K$ of Theorem~\ref{thm:primestep}(1), which we call \emph{immediate failures}, admit a complete description.

\begin{Theorem}
\label{thm:immediate}
Let $a\ge0$ have the candidate $K$, and put $g=a+1-K$ and $u=(p-1)K+p$. Then $a$ is an immediate failure if and only if $u\mid p^g+j$ for some $j\in\{1,\dots,p-1\}$; in that case $e=(p^g+j)/u$ satisfies $2\le e\le p-1$. Consequently, there are no immediate failures for $p=2$; for $p=3$ the immediate failures are exactly the exponents of Theorem~\ref{thm:primefamilies}(3); and for every prime $p$ the immediate failures are the exponents $K+g-1$ obtained from the triples $(g,e,j)$ with $2\le e\le p-1$, $1\le j\le p-1$, $e\mid p^g+j$, $u=(p^g+j)/e\equiv1\pmod{p-1}$, $u\ge p$ and $u\le p^g\le p(u-1)$, through $K=(u-p)/(p-1)$. In particular, there are at most $(p-1)(p-2)$ immediate failures with a given $g$.
\end{Theorem}
\begin{proof}
Step 1 (the quantities $d$ and $w_0$). Since $K$ is the candidate of $a$, $g=g(K)$, and the proof of Theorem~\ref{thm:primes}(3) gives $u\le p^g\le p(u-1)$. Hence $d=\lfloor p^g/u\rfloor$ satisfies $1\le d\le p-1$, and $w_0=p^g-du$ satisfies $0\le w_0<u$.

Step 2 (the criterion). Since $(p-1)K=u-p$, the exponent $a$ is an immediate failure if and only if $u-p<w_0<u$, that is $w_0=u-j$ with $j\in\{1,\dots,p-1\}$, that is $p^g+j=(d+1)u$. Conversely, if $u\mid p^g+j$ with $1\le j\le p-1$ and $e=(p^g+j)/u$, then $p^g=(e-1)u+(u-j)$ with $0<u-j<u$, because $j\le p-1<u$; by the uniqueness of the Euclidean division, $d=e-1$ and $w_0=u-j>u-p$. This proves the first statement, with $e=d+1$.

Step 3 (the range of $e$). By Step 1, $e=d+1\ge2$; and $eu=p^g+j\le p(u-1)+p-1<pu$ gives $e\le p-1$. For $p=2$ the range $2\le e\le p-1$ is empty, so there are no immediate failures.

Step 4 (the parametrization). If $a$ is an immediate failure, Steps 1--3 give a triple $(g,e,j)$ with $2\le e\le p-1$, $1\le j\le p-1$, $e\mid p^g+j$ and $u=(p^g+j)/e$; moreover $u=(p-1)K+p\equiv1\pmod{p-1}$, $u\ge p$ and $u\le p^g\le p(u-1)$. Conversely, given a triple with these properties, $K=(u-p)/(p-1)$ is a nonnegative integer with $(p-1)K+p=u$; the inequality $p^g\ge u=(p-1)(K+1)+1$ and the inequality $p^{g-1}\le u-1$ say that $g$ is the least integer with $p^g\ge(p-1)(K+1)+1$, and $g\ge1$ because $p^g\ge u\ge p$, so $g=g(K)$ and $K+g-1$ has the candidate $K$; and $u\mid p^g+j$, so $K+g-1$ is an immediate failure by Step 2.

Step 5 (the case $p=3$). Here $e=2$ and $j\in\{1,2\}$; the condition $2\mid3^g+j$ forces $j=1$, and $u=(3^g+1)/2$ satisfies $u\equiv1\pmod2$ exactly when $3^g\equiv1\pmod4$, that is when $g$ is even. Then $K=(u-3)/2=(3^g-5)/4$, which is the integer $K=(p^g-2p+1)/(2(p-1))$ of Theorem~\ref{thm:primefamilies}(3) for $p=3$; conversely, for every even $g\ge2$ the proof of Theorem~\ref{thm:primefamilies}(3) gives $u\ge3$ and $u\le3^g\le3(u-1)$, so the triple $(g,2,1)$ satisfies the conditions of Step 4.

Step 6 (the count). For a given $g$, each of the $(p-2)(p-1)$ pairs $(e,j)$ gives at most one $u$, hence at most one exponent.
\end{proof}

The sets of successful $p$-states satisfy the analogues of Proposition~\ref{prop:symmetry} and Theorem~\ref{thm:bottomup}. For $K\ge0$ let $S^{(p)}_K$ be the set of $w$ such that $(K,w)$ is a successful $p$-state, and $N_p(K)=|S^{(p)}_K|$; let $u_K=(p-1)K+p$.

\begin{Theorem}
\label{thm:primebottomup}
\begin{enumerate}
\item $S^{(p)}_0=\{0\}$, and for every $K\ge0$, $S^{(p)}_{K+1}=\{(w+du_K)/p:\ w\in S^{(p)}_K,\ 0\le d\le p-1,\ p\mid w+du_K\}$, the elements obtained from distinct pairs $(w,d)$ being distinct.
\item If $p\nmid K$, then for each $w\in S^{(p)}_K$ exactly one $d\in\{0,\dots,p-1\}$ satisfies $p\mid w+du_K$, and $N_p(K+1)=N_p(K)$.
\item If $p\mid K$, then $S^{(p)}_{K+1}=\bigcup_{d=0}^{p-1}\bigl(B+d\,u_K/p\bigr)$ with $B=\{w/p:\ w\in S^{(p)}_K,\ p\mid w\}$, the $p$ sets being disjoint; thus $N_p(K+1)=p\,\#\{w\in S^{(p)}_K:\ p\mid w\}$.
\item For every $K\ge0$, $w\in S^{(p)}_K$ if and only if $(p-1)K-w\in S^{(p)}_K$.
\end{enumerate}
An exponent $a$ with candidate $K$ belongs to $\mathcal{A}_p$ if and only if $w_0\le(p-1)K$ and $w_0\in S^{(p)}_K$, with $w_0$ as in Theorem~\ref{thm:primestep}(1).
\end{Theorem}
\begin{proof}
(1) $\mathcal{E}^{(p)}_0=\{0\}$ gives $S^{(p)}_0=\{0\}$. By Theorem~\ref{thm:primes}(2), $p^{K+1}w'\in\mathcal{E}^{(p)}_{K+1}$ if and only if $p^{K+1}w'=dt_K+p^Kw$ with $0\le d\le p-1$ and $p^Kw\in\mathcal{E}^{(p)}_K$; since $t_K=p^Ku_K$, this is $pw'=w+du_K$, and $0\le w\le(p-1)K$ holds for every element $p^Kw$ of $\mathcal{E}^{(p)}_K$. Distinct pairs $(w,d)$ give distinct representations, hence distinct $w'$ by Theorem~\ref{thm:primes}(2). (2) $u_K\equiv(p-1)K\equiv-K\pmod p$ is invertible modulo $p$ when $p\nmid K$. (3) If $p\mid K$, then $p\mid u_K$, and $p\mid w+du_K$ is $p\mid w$ for all $d$; the sets are disjoint because $B\subseteq[0,(p-1)K/p]$ and $u_K/p=(p-1)K/p+1$. (4) By Lemma~\ref{lem:cp}(2), $\sum_{i<K}(p-1)t_i=(p-1)Kp^K$; replacing every digit $d_i$ by $p-1-d_i$ maps a representation of $p^Kw$ to one of $p^K((p-1)K-w)$. The last statement is Theorem~\ref{thm:primestep}(1).
\end{proof}

For $p=2$, Theorem~\ref{thm:primebottomup} is Theorem~\ref{thm:bottomup} and Proposition~\ref{prop:symmetry} after the change of index of Section~\ref{sec:primes}.

The exponents accepted without any step of the recursion are also described completely; this is the analogue of Theorem~\ref{thm:firststep}(1).

\begin{Proposition}
\label{prop:primezero}
Let $a\ge0$ have the candidate $K$, and put $g=a+1-K$, $u=(p-1)K+p$ and $w_0$ as in Theorem~\ref{thm:primestep}(1). Then $w_0=0$ if and only if $u=p^g$, that is $K=(p^g-p)/(p-1)$. In that case $a\in\mathcal{A}_p$, and $a=K+g-1$ is an exponent of Theorem~\ref{thm:primefamilies}(1); conversely every exponent of Theorem~\ref{thm:primefamilies}(1) has $w_0=0$.
\end{Proposition}
\begin{proof}
By the proof of Theorem~\ref{thm:primes}(3), $d=\lfloor p^g/u\rfloor$ satisfies $1\le d\le p-1$, and $w_0=p^g-du$. If $w_0=0$, then $u$ divides $p^g$, so $u=p^j$ with $0\le j\le g$ and $d=p^{g-j}$; since $1\le d\le p-1$, $j=g$ and $u=p^g$. Conversely, if $u=p^g$ then $d=1$ and $w_0=0$. In that case $w_0=0\le(p-1)K$ and the $p$-state $(K,0)$ is successful, so $a\in\mathcal{A}_p$ by Theorem~\ref{thm:primestep}; and $u=p^g$ is $K=(p^g-p)/(p-1)$, the integer of Theorem~\ref{thm:primefamilies}(1). Conversely, for $g\ge1$ and $K=(p^g-p)/(p-1)$, $c_p(p^K)=p^{K+g-1}$ by Theorem~\ref{thm:primefamilies}(1), so by Theorem~\ref{thm:primes} the exponent $K+g-1$ has the candidate $K$ and $g=g(K)$; and $u=p^g$ gives $w_0=0$.
\end{proof}

Table~\ref{tab:scope} lists, for each result on $c$, the corresponding result on $c_p$. For a general prime, the exponents classified completely are those decided before the first step of the recursion of Theorem~\ref{thm:primestep}(2): the exponents without candidate (Theorem~\ref{thm:primes}(3)), the exponents with $w_0=0$ (Proposition~\ref{prop:primezero}) and the immediate failures (Theorem~\ref{thm:immediate}). The classification of the exponents decided in exactly one step (Theorem~\ref{thm:firststep}(2) and~(3)), the forest of Theorem~\ref{thm:forest} and the families of Theorem~\ref{thm:symfamilies} are proved for $p=2$ only.

\begin{table}[H]
\centering
\caption{The results for $p=2$ and the corresponding results for an arbitrary prime $p$.}
\label{tab:scope}
\begin{tabular}{lll}
\toprule
Result & $p=2$ & arbitrary prime $p$\\
\midrule
digit formula & Lemma~\ref{lem:cformula} & Lemma~\ref{lem:cp}(3)\\
reduction to digit sums & Theorem~\ref{thm:equiv} & Theorem~\ref{thm:primes}(1)\\
unique candidate, exponents without candidate & Theorem~\ref{thm:leading} & Theorem~\ref{thm:primes}(3)\\
recursion & Theorem~\ref{thm:step} & Theorem~\ref{thm:primestep}\\
exponents accepted without any step & Theorem~\ref{thm:firststep}(1) & Proposition~\ref{prop:primezero}\\
immediate failures & none (Theorem~\ref{thm:immediate}) & Theorem~\ref{thm:immediate}\\
exponents decided in exactly one step & Theorem~\ref{thm:firststep}(2), (3) & not treated\\
forest of the states & Theorem~\ref{thm:forest} & not treated\\
symmetry of the successful states & Proposition~\ref{prop:symmetry} & Theorem~\ref{thm:primebottomup}(4)\\
bottom-up recursion & Theorem~\ref{thm:bottomup} & Theorem~\ref{thm:primebottomup}(1)--(3)\\
explicit families & Theorems~\ref{thm:members}, \ref{thm:nonmembers}, \ref{thm:symfamilies} & Theorem~\ref{thm:primefamilies}\\
lower bounds for the counting functions & Theorems~\ref{thm:counting}, \ref{thm:counting2} & Theorem~\ref{thm:primefamilies} ($p$ odd)\\
\bottomrule
\end{tabular}
\end{table}

\section{Experiments}
\label{sec:experiments}
All computations of this section were made by the script \texttt{powers\_of\_two\_c.py}, which was written with Claude Opus 5.5 and run by the author. The script uses exact integer arithmetic only. It requires Python~3.12 and the Python package NumPy; the run reported here used Python~3.12.3 and NumPy~2.4.6. NumPy is used only for the sets $S_J$ (Sections~\ref{subsec:states-exp}--\ref{subsec:bottomup-exp}); without it the script runs in pure Python with $J\le8192$ and $J\le16384$ for the two recursions. The run reported here is obtained with the command \texttt{python powers\_of\_two\_c.py --xmax 20000 --jmax2 262144 --pxmax 6000 --primes 3,5,7,11 --kmax 20000}; the script writes its output, from which the tables of this section are taken, to the file \texttt{results\_powers\_of\_two\_c.txt}. The whole run took $415.6$ seconds. The script performs $145$ checks, each of which prints a line with the result, and all of them passed.

\paragraph{Parameters} The parameters of the run are: $2^{20}$ for the range of the check of Lemma~\ref{lem:cformula}; $2^{24}$ for the brute-force search; $4000$ for the greedy algorithm on big integers; $x\le20000$ for the counting functions; $h\le300$ for the closed-form checks of the families; $h\le18$ for the runs of Algorithm~\ref{alg:membership} on the families; $J\le65536$ for the sets $S_J$ computed with the recursion of Theorem~\ref{thm:step}; $J\le262144$ for the sets $S_J$ computed with the recursion of Theorem~\ref{thm:bottomup}; $a\le6000$ for the recursion of Theorem~\ref{thm:primestep} with the primes $p=3,5,7,11$; $a\le100000$ for the immediate failures; $K\le20000$ for the recursion of Theorem~\ref{thm:primebottomup}; $10^6$ for the confirmation of the families of Nicolas by Algorithm~\ref{alg:membership}; $a\le100000$ for the exponents with $w_0=0$; and $x\le10^5$ for the confirmation of the family exponents of Table~\ref{tab:explicit} by Algorithm~\ref{alg:membership}.

\paragraph{The three methods} The script decides the membership of an exponent $a$ in $\mathcal{A}$ by three independent methods.
\begin{enumerate}
\item Brute-force search. The script computes $c(n)$ for $n=1,2,\dots,2^{24}$ from the definition~\eqref{eq:cdef}, by adding $2^{v_2(n)}$ to the running sum, and records every $n$ for which $c(n)$ is a power of $2$. Since $c$ is strictly increasing, this decides the membership of every exponent $a$ with $2^a\le c(2^{24})$. This method uses none of the results of the paper.
\item Greedy algorithm on big integers. The script starts from $V=2^{a+3}$ and, for $j=a+3,a+2,\dots,1$ in this order, replaces $V$ by $V-j2^j$ whenever $j2^j\le V$; it returns $a\in\mathcal{A}$ if and only if the final value of $V$ is $0$, and in that case the set $T$ of the indices $j$ that were subtracted. By Lemma~\ref{lem:greedy} and Theorem~\ref{thm:equiv} this decides the membership of $a$. This method handles integers of $a+4$ binary digits and uses only Sections~\ref{sec:reformulation} and~\ref{sec:leading} up to Lemma~\ref{lem:greedy}.
\item Algorithm~\ref{alg:membership}, which handles only integers at most $2K\le2a+6$ in its loop (Corollary~\ref{cor:algo}).
\end{enumerate}
The sets $S_J$ are also computed by two independent methods, the recursion of Theorem~\ref{thm:step} (Section~\ref{subsec:states-exp}) and the recursion of Theorem~\ref{thm:bottomup} (Section~\ref{subsec:bottomup-exp}), and for the odd primes the script uses the analogues of the three methods above (Section~\ref{subsec:primes-exp}) and of the two recursions (Section~\ref{subsec:primes2-exp}).

\subsection{Verification of the proved statements}
\label{subsec:verification}
The identity~\eqref{eq:cformula} holds for $1\le n\le2^{20}$, the formula $c(2^r)=2^{r-1}(r+2)$ holds for $0\le r<200$, and $c(1),\dots,c(16)$ agree with the table of Section~7 of~\cite{nicolas2005open}. The brute-force search over $1\le n\le2^{24}$ reaches $c(2^{24})=218103808$, so it decides the membership of every exponent $0\le a\le27$. Table~\ref{tab:brute} lists the exponents found, with the integer $n$ such that $c(n)=2^a$. For all $0\le a\le27$, the brute-force search, the big-integer greedy algorithm and Algorithm~\ref{alg:membership} return the same answer, and for the exponents in $\mathcal{A}$ the integer $n=\sum_{j\in T}2^{j-2}$ of Corollary~\ref{cor:algo} equals the integer found by the search.

\begin{table}[H]
\centering
\caption{The exponents $0\le a\le27$ with $2^a\in c(\mathbb{N})$, and the integer $n$ with $c(n)=2^a$, found by the brute-force search over $n\le2^{24}$. The other exponents $a\le27$ are $1,4,6,7,9,18,21,23,24,26,27$.}
\label{tab:brute}
\begin{tabular}{rrrrrrrr}
\toprule
$a$ & $n$ & $a$ & $n$ & $a$ & $n$ & $a$ & $n$\\
\midrule
$0$ & $1$ & $10$ & $255$ & $14$ & $2624$ & $19$ & $65535$\\
$2$ & $3$ & $11$ & $447$ & $15$ & $4864$ & $20$ & $122111$\\
$3$ & $4$ & $12$ & $768$ & $16$ & $8960$ & $22$ & $433407$\\
$5$ & $15$ & $13$ & $1471$ & $17$ & $16384$ & $25$ & $3023616$\\
$8$ & $64$ & & & & & &\\
\bottomrule
\end{tabular}
\end{table}

For $0\le a\le4000$, Algorithm~\ref{alg:membership} and the big-integer greedy algorithm return the same answer, the set $T$ produced by Algorithm~\ref{alg:membership} is the set produced by the greedy algorithm, and for the exponents $a\le1500$ in $\mathcal{A}$ the integer $n$ of Corollary~\ref{cor:algo} satisfies $c(n)=2^a$. The values $3\le b\le5000$ not taken by $\beta$ are $4,7,12,21,38,71,136,265,522,1035,2060,4109$, that is $2^r+r+1$ for $1\le r\le12$, as stated in Theorem~\ref{thm:leading}, and $0\le2^h-K\le K-2$ holds for $2\le K<2^{16}$. For $0\le a\le20000$, Algorithm~\ref{alg:membership} performs at most $K-2$ iterations and handles integers at most $2K$ in its loop, as stated in Corollary~\ref{cor:algo}; the largest number of iterations is $19781$.

For Theorem~\ref{thm:members}(2), the $295$ pairs $(k,h)$ with $h\le300$ give integers $K$ with $2^{h-1}<K<2^h$, $K-s\ge2$ and $K(2^s+1)-s=2^{h+s}$, which is the identity used in the proof of~\eqref{eq:member}; the equality~\eqref{eq:member} itself was evaluated with Lemma~\ref{lem:cformula} for $h\le16$. For Theorem~\ref{thm:nonmembers}, the $310$ pairs $(s,h)$ with $h\le300$ give integers $K$ with $2^{h-1}<K<2^h$, the least $\sigma$ of Theorem~\ref{thm:step} equals $s$, and $2^{s-1}w+s=J+1$. Table~\ref{tab:families} lists the pairs with $h\le18$; on each of them Algorithm~\ref{alg:membership} returns the answer of the theorem, a member for Theorem~\ref{thm:members} and a failure at the first iteration for Theorem~\ref{thm:nonmembers}, and the big-integer greedy algorithm agrees for $a\le4000$. The exponents $a+(2^a-11)/3$ for odd $3\le a\le15$ are in $\mathcal{A}$, the exponents $a+(2^a-10)/3$ for even $4\le a\le14$ are not, and the exponents $2^r+r-2$, $1\le r<40$, have no candidate $K$.

\begin{table}[H]
\centering
\caption{The families of Theorems~\ref{thm:members}(2) and~\ref{thm:nonmembers} with $h\le18$: the parameter $s$, the integer $K$ and the exponent $a=K+h-3$.}
\label{tab:families}
\begin{tabular}{rrrr@{\qquad}rrrr}
\toprule
\multicolumn{4}{c}{Members (Theorem~\ref{thm:members})} & \multicolumn{4}{c}{Non-members (Theorem~\ref{thm:nonmembers})}\\
$s$ & $h$ & $K$ & $a$ & $s$ & $h$ & $K$ & $a$\\
\midrule
$1$ & $2$ & $3$ & $2$ & $2$ & $3$ & $6$ & $6$\\
$1$ & $4$ & $11$ & $12$ & $2$ & $5$ & $22$ & $24$\\
$1$ & $6$ & $43$ & $46$ & $2$ & $7$ & $86$ & $90$\\
$1$ & $8$ & $171$ & $176$ & $2$ & $9$ & $342$ & $348$\\
$1$ & $10$ & $683$ & $690$ & $2$ & $11$ & $1366$ & $1374$\\
$1$ & $12$ & $2731$ & $2740$ & $2$ & $13$ & $5462$ & $5472$\\
$1$ & $14$ & $10923$ & $10934$ & $2$ & $15$ & $21846$ & $21858$\\
$1$ & $16$ & $43691$ & $43704$ & $2$ & $17$ & $87382$ & $87396$\\
$1$ & $18$ & $174763$ & $174778$ & $4$ & $8$ & $228$ & $233$\\
$2$ & $5$ & $26$ & $28$ & $4$ & $14$ & $14564$ & $14575$\\
$2$ & $9$ & $410$ & $416$ & $8$ & $17$ & $130056$ & $130070$\\
$2$ & $13$ & $6554$ & $6564$ & $3$ & $3$ & $7$ & $7$\\
$2$ & $17$ & $104858$ & $104872$ & $3$ & $7$ & $103$ & $107$\\
$4$ & $10$ & $964$ & $971$ & $3$ & $11$ & $1639$ & $1647$\\
$4$ & $18$ & $246724$ & $246739$ & $3$ & $15$ & $26215$ & $26227$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The counting functions}
\label{subsec:counting-exp}
Table~\ref{tab:counting} gives $A(x)$ and $B(x)$ for $x=1000,2000,\dots,20000$, computed with Algorithm~\ref{alg:membership}. The exponent $a=0$ belongs to $\mathcal{A}$ because $c(1)=1=2^0$, and the number $A(x)-1$ of exponents $1\le a\le x$ in $\mathcal{A}$ coincides with the table of Nicolas~\cite{nicolas2005open} at the ten values $x=1000,\dots,10000$. In the range $x\le20000$ the ratio $A(x)/x$ takes values between $0.5132$, at $x=6000$, and $0.7418$, at $x=20000$, and $B(x)$ increases by $42$ between $x=15000$ and $x=20000$.

\begin{table}[H]
\centering
\caption{The counting functions $A(x)$ and $B(x)$ of~\eqref{eq:Adef}, and the values of the table of Nicolas~\cite{nicolas2005open}, which count the exponents $1\le a\le x$.}
\label{tab:counting}
\begin{tabular}{rrrrr@{\qquad}rrrr}
\toprule
$x$ & $A(x)$ & $B(x)$ & $A(x)/x$ & Nicolas & $x$ & $A(x)$ & $B(x)$ & $A(x)/x$\\
\midrule
$1000$ & $636$ & $365$ & $0.6360$ & $635$ & $11000$ & $6664$ & $4337$ & $0.6058$\\
$2000$ & $1375$ & $626$ & $0.6875$ & $1374$ & $12000$ & $7332$ & $4669$ & $0.6110$\\
$3000$ & $1788$ & $1213$ & $0.5960$ & $1787$ & $13000$ & $8133$ & $4868$ & $0.6256$\\
$4000$ & $2406$ & $1595$ & $0.6015$ & $2405$ & $14000$ & $8939$ & $5062$ & $0.6385$\\
$5000$ & $2749$ & $2252$ & $0.5498$ & $2748$ & $15000$ & $9878$ & $5123$ & $0.6585$\\
$6000$ & $3079$ & $2922$ & $0.5132$ & $3078$ & $16000$ & $10867$ & $5134$ & $0.6792$\\
$7000$ & $3647$ & $3354$ & $0.5210$ & $3646$ & $17000$ & $11855$ & $5146$ & $0.6974$\\
$8000$ & $4381$ & $3620$ & $0.5476$ & $4380$ & $18000$ & $12847$ & $5154$ & $0.7137$\\
$9000$ & $5228$ & $3773$ & $0.5809$ & $5227$ & $19000$ & $13842$ & $5159$ & $0.7285$\\
$10000$ & $5964$ & $4037$ & $0.5964$ & $5963$ & $20000$ & $14836$ & $5165$ & $0.7418$\\
\bottomrule
\end{tabular}
\end{table}

Among the $5165$ exponents $0\le a\le20000$ outside $\mathcal{A}$, $14$ have no candidate $K$ (the exponents $2^r+r-2$, $1\le r\le14$), $11$ are rejected by Algorithm~\ref{alg:membership} at its first iteration, and $5140$ at a later iteration. The script checks that the $11$ exponents rejected at the first iteration are exactly the $11$ exponents $a\le20000$ given by Theorem~\ref{thm:nonmembers}, all listed in Table~\ref{tab:families}: $6,24,90,348,1374,5472$ ($s=2$), $233,14575$ ($s=4$) and $7,107,1647$ ($s=3$). It also checks that the $14$ exponents $a\le20000$ in $\mathcal{A}$ decided without any iteration, $0,3,8,17,34,67,132,261,518,1031,2056,4105,8202,16395$, are exactly those of Theorem~\ref{thm:members}(1), and that the $11$ exponents $a\le20000$ in $\mathcal{A}$ decided after exactly one iteration, $2,12,28,46,176,416,690,971,2740,6564,10934$, are exactly those of Theorem~\ref{thm:members}(2). These three checks confirm Theorem~\ref{thm:firststep} for $a\le20000$.

Table~\ref{tab:iterations} gives the number of iterations of Algorithm~\ref{alg:membership} for the $19987$ exponents $0\le a\le20000$ that have a candidate $K$. Among them, $14751$ members and $5072$ non-members require at least $10$ iterations, that is $99.2\%$ of them, and the largest number of iterations is $19781$.

\begin{table}[H]
\centering
\caption{Number of iterations of Algorithm~\ref{alg:membership} for the exponents $0\le a\le20000$ with a candidate $K$; the last row counts the exponents with at least $10$ iterations.}
\label{tab:iterations}
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
iterations & members & non-members & iterations & members & non-members\\
\midrule
$0$ & $14$ & $0$ & $5$ & $6$ & $8$\\
$1$ & $11$ & $11$ & $6$ & $8$ & $8$\\
$2$ & $7$ & $9$ & $7$ & $12$ & $9$\\
$3$ & $6$ & $4$ & $8$ & $7$ & $10$\\
$4$ & $9$ & $10$ & $9$ & $5$ & $10$\\
 & & & $\ge10$ & $14751$ & $5072$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:blocks} gives, for each $h\le14$, the number of candidates $K\in(2^{h-1},2^h]$, which is $2^{h-1}$, and the number of them for which $\beta(K)-3\in\mathcal{A}$. For $5\le h\le14$ the proportion takes values between $0.5000$, at $h=6$, and $0.8198$, at $h=14$.

\begin{table}[H]
\centering
\caption{Candidates $K\in(2^{h-1},2^h]$ and the number of them with $\beta(K)-3\in\mathcal{A}$.}
\label{tab:blocks}
\begin{tabular}{rrrr@{\qquad}rrrr}
\toprule
$h$ & candidates & members & proportion & $h$ & candidates & members & proportion\\
\midrule
$1$ & $1$ & $1$ & $1.0000$ & $8$ & $128$ & $103$ & $0.8047$\\
$2$ & $2$ & $2$ & $1.0000$ & $9$ & $256$ & $192$ & $0.7500$\\
$3$ & $4$ & $2$ & $0.5000$ & $10$ & $512$ & $277$ & $0.5410$\\
$4$ & $8$ & $8$ & $1.0000$ & $11$ & $1024$ & $744$ & $0.7266$\\
$5$ & $16$ & $10$ & $0.6250$ & $12$ & $2048$ & $1054$ & $0.5146$\\
$6$ & $32$ & $16$ & $0.5000$ & $13$ & $4096$ & $2087$ & $0.5095$\\
$7$ & $64$ & $45$ & $0.7031$ & $14$ & $8192$ & $6716$ & $0.8198$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The bounds of Theorem~\ref{thm:counting}}
\label{subsec:bounds-exp}
Table~\ref{tab:bounds} compares, for $H=\lfloor\log_2x\rfloor-1$, the number of exponents produced by the families in the proof of Theorem~\ref{thm:counting} with the explicit lower bound $2H-\log_2H-3$ for the members, and with $A(x)$ and $B(x)$ when $x\le20000$. For every $x$ of the table the family exponents are at most $x$, the member and non-member families are disjoint, the number of member exponents is at least $2H-\log_2H-3$, and for $x\le20000$ every member exponent is in $\mathcal{A}$ and every non-member exponent is not. For $x\le10000$ the families account for at most $21$ of the $A(x)$ members and $21$ of the $B(x)$ non-members.

\begin{table}[H]
\centering
\caption{Number of family exponents up to $x$ (members of Theorem~\ref{thm:members}, non-members of Theorems~\ref{thm:leading} and~\ref{thm:nonmembers}), the bound $2H-\log_2H-3$ of the proof of Theorem~\ref{thm:counting}, and the exact $A(x)$ and $B(x)$ for $x\le10000$.}
\label{tab:bounds}
\begin{tabular}{rrrrrrr}
\toprule
$x$ & $H$ & members (families) & $2H-\log_2H-3$ & $A(x)$ & non-members (families) & $B(x)$\\
\midrule
$16$ & $3$ & $4$ & $1.42$ & $12$ & $5$ & $5$\\
$64$ & $5$ & $8$ & $4.68$ & $38$ & $8$ & $27$\\
$256$ & $7$ & $11$ & $8.19$ & $182$ & $12$ & $75$\\
$1000$ & $8$ & $13$ & $10.00$ & $636$ & $14$ & $365$\\
$4096$ & $11$ & $19$ & $15.54$ & $2449$ & $20$ & $1648$\\
$10000$ & $12$ & $21$ & $17.42$ & $5964$ & $21$ & $4037$\\
$65536$ & $15$ & $26$ & $23.09$ & -- & $28$ & --\\
$10^{6}$ & $18$ & $33$ & $28.83$ & -- & $33$ & --\\
$10^{9}$ & $28$ & $52$ & $48.19$ & -- & $53$ & --\\
$10^{12}$ & $38$ & $73$ & $67.75$ & -- & $74$ & --\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The successful states}
\label{subsec:states-exp}
The script computes the sets $S_J$ for all $J\le65536$, row by row, from Theorem~\ref{thm:step}: $w\in S_J$ if and only if $w=0$, or the iteration from $(J,w)$ does not fail and its result $(J-s,w')$ satisfies $w'\in S_{J-s}$. The values of $N(J)$ obtained in this way agree with Algorithm~\ref{alg:membership} for $J<200$ and for ten random $J$ in $[200,1500]$, and Algorithm~\ref{alg:membership} agrees with the big-integer greedy algorithm on all states with $J<120$. The symmetry of Proposition~\ref{prop:symmetry} holds for every $J\le65536$. The values of $N(J)$ printed by the script, for $J\le64$ and near each power of $2$ up to $2^{16}$, satisfy Proposition~\ref{prop:Npairs}. Table~\ref{tab:NJ} gives the extreme and mean values of $N(J)/J$ on the dyadic ranges. The integers $J\le65536$ with $N(J)=J$, that is with every state successful, are $1,2,4,12,16,17356,17360,17376,17632$.

\begin{table}[H]
\centering
\caption{The minimum, maximum and mean of $N(J)/J$ for $2^m\le J<2^{m+1}$, $0\le m\le15$, with the integers $J$ where the minimum and maximum are attained.}
\label{tab:NJ}
\begin{tabular}{rrrrrr}
\toprule
$m$ & $\min N(J)/J$ & at $J$ & $\max N(J)/J$ & at $J$ & mean $N(J)/J$\\
\midrule
$0$ & $1.0000$ & $1$ & $1.0000$ & $1$ & $1.0000$\\
$1$ & $0.6667$ & $3$ & $1.0000$ & $2$ & $0.8333$\\
$2$ & $0.5714$ & $7$ & $1.0000$ & $4$ & $0.7595$\\
$3$ & $0.4444$ & $9$ & $1.0000$ & $12$ & $0.7565$\\
$4$ & $0.5161$ & $31$ & $1.0000$ & $16$ & $0.7090$\\
$5$ & $0.4364$ & $55$ & $0.9412$ & $34$ & $0.6160$\\
$6$ & $0.4507$ & $71$ & $0.9355$ & $124$ & $0.7170$\\
$7$ & $0.5561$ & $187$ & $0.9846$ & $130$ & $0.8218$\\
$8$ & $0.5727$ & $447$ & $0.9927$ & $274$ & $0.7646$\\
$9$ & $0.2976$ & $699$ & $0.7489$ & $876$ & $0.5527$\\
$10$ & $0.3962$ & $2019$ & $0.9245$ & $1298$ & $0.7189$\\
$11$ & $0.2440$ & $2787$ & $0.7865$ & $3260$ & $0.5317$\\
$12$ & $0.1846$ & $5027$ & $0.8713$ & $8098$ & $0.5086$\\
$13$ & $0.5205$ & $9899$ & $0.9999$ & $15362$ & $0.8212$\\
$14$ & $0.8215$ & $26105$ & $1.0000$ & $17632$ & $0.9672$\\
$15$ & $0.7311$ & $39643$ & $0.9937$ & $51332$ & $0.8992$\\
\bottomrule
\end{tabular}
\end{table}

By Proposition~\ref{prop:Ncount}(2), the sets $S_J$ give the members of $\mathcal{A}$ with candidate $K\le65537$, hence $A(x)$ for $x\le65551=\beta(65537)-3$. The value $A(20000)=14836$ obtained in this way agrees with Section~\ref{subsec:counting-exp}. Table~\ref{tab:blocks16} gives, for $h\le16$, the proportion of members among the candidates $K\in(2^{h-1},2^h]$ and the mean of $N(K-1)/(K-1)$ over the same $K$; for $7\le h\le16$ the two numbers differ by at most $0.0171$. Table~\ref{tab:counting65} gives $A(x)$ for $x=25000,30000,\dots,65000$. For $x=1000,2000,\dots,65000$, the ratio $A(x)/x$ takes values between $0.5132$, at $x=6000$, and $0.8654$, at $x=62000$.

\begin{table}[H]
\centering
\caption{Members among the candidates $K\in(2^{h-1},2^h]$, and the mean of $N(J)/J$ over $J=K-1$ for the same $K$.}
\label{tab:blocks16}
\begin{tabular}{rrrrr@{\qquad}rrrrr}
\toprule
$h$ & candidates & members & proportion & mean $N/J$ & $h$ & candidates & members & proportion & mean $N/J$\\
\midrule
$1$ & $1$ & $1$ & $1.0000$ & $1.0000$ & $9$ & $256$ & $192$ & $0.7500$ & $0.7646$\\
$2$ & $2$ & $2$ & $1.0000$ & $0.8333$ & $10$ & $512$ & $277$ & $0.5410$ & $0.5527$\\
$3$ & $4$ & $2$ & $0.5000$ & $0.7595$ & $11$ & $1024$ & $744$ & $0.7266$ & $0.7189$\\
$4$ & $8$ & $8$ & $1.0000$ & $0.7565$ & $12$ & $2048$ & $1054$ & $0.5146$ & $0.5317$\\
$5$ & $16$ & $10$ & $0.6250$ & $0.7090$ & $13$ & $4096$ & $2087$ & $0.5095$ & $0.5086$\\
$6$ & $32$ & $16$ & $0.5000$ & $0.6160$ & $14$ & $8192$ & $6716$ & $0.8198$ & $0.8212$\\
$7$ & $64$ & $45$ & $0.7031$ & $0.7170$ & $15$ & $16384$ & $15878$ & $0.9691$ & $0.9672$\\
$8$ & $128$ & $103$ & $0.8047$ & $0.8218$ & $16$ & $32768$ & $29503$ & $0.9004$ & $0.8992$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering
\caption{The counting function $A(x)$ for $25000\le x\le65000$, obtained from the sets $S_J$.}
\label{tab:counting65}
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
$x$ & $A(x)$ & $A(x)/x$ & $x$ & $A(x)$ & $A(x)/x$\\
\midrule
$25000$ & $19692$ & $0.7877$ & $50000$ & $42335$ & $0.8467$\\
$30000$ & $24433$ & $0.8144$ & $55000$ & $47180$ & $0.8578$\\
$35000$ & $29021$ & $0.8292$ & $60000$ & $51819$ & $0.8637$\\
$40000$ & $33160$ & $0.8290$ & $65000$ & $56153$ & $0.8639$\\
$45000$ & $37737$ & $0.8386$ & & &\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The forest of states}
\label{subsec:forest-exp}
The script checks Theorem~\ref{thm:forest} as follows. The number $F(J)$ of failing states obtained from the rows equals the number given by part (1) for every $J\le65536$, and the largest value of $F(J)$ in this range is $3$. The sum $\sum_{J\le L}F(J)$ equals $\sum_{\sigma=2}^{L}\lfloor(L+1-\sigma)/2^{\sigma-1}\rfloor$ for $L=10,100,1000,10000,65536$, with the values $6,94,991,9991,65519$. Every state $(J',w')$ with $J'\le600$ has exactly $v_2(J'+1+w')$ preimages under $\Phi$, counted by applying $\Phi$ to all states of levels up to $613$, and the recursion of part (3) for $N(J)$ holds for $J\le1200$.

The script labels every state by the root of its tree and counts, at the levels $J=2^m$, $5\le m\le16$, the number of distinct trees among the $J$ states of the level and the shares of the largest trees (Table~\ref{tab:trees}). At each of these levels the largest tree is the tree of the root $(1,0)$, and its share equals $N(J)/(2J)$, as stated by Proposition~\ref{prop:roots}. At the level $J=65536$, the ten largest trees are those of the roots $(1,0)$, $(47321,0)$, $(51081,0)$, $(47257,0)$ and $(9631,0)$, with $29090$, $16376$, $6838$, $2810$ and $1962$ states, and those of the failing states of the levels $61364$ ($s=5$), $61361$ ($s=2$), $52582$ ($s=3$), $52581$ ($s=2$) and $56327$ ($s=8$), with $1614$, $1614$, $1578$, $1578$ and $386$ states.

\begin{table}[H]
\centering
\caption{The trees of the forest at the levels $J=2^m$: the number of distinct trees among the $J$ states of the level, the proportion $N(J)/J$ of successful states, and the shares of the largest tree, which is the tree of $(1,0)$ at every level, and of the $5$ and $10$ largest trees.}
\label{tab:trees}
\begin{tabular}{rrrrrr}
\toprule
$J$ & trees & $N(J)/J$ & tree of $(1,0)$ & $5$ largest & $10$ largest\\
\midrule
$32$ & $8$ & $0.6250$ & $0.3125$ & $0.8750$ & $1.0000$\\
$64$ & $12$ & $0.5625$ & $0.2812$ & $0.7188$ & $0.9688$\\
$128$ & $9$ & $0.9375$ & $0.4688$ & $0.9531$ & $1.0000$\\
$256$ & $15$ & $0.8438$ & $0.4219$ & $0.8047$ & $0.9531$\\
$512$ & $17$ & $0.7422$ & $0.3711$ & $0.7188$ & $0.9102$\\
$1024$ & $20$ & $0.5469$ & $0.2734$ & $0.7422$ & $0.9355$\\
$2048$ & $21$ & $0.5293$ & $0.2646$ & $0.7783$ & $0.9521$\\
$4096$ & $25$ & $0.4668$ & $0.2334$ & $0.6982$ & $0.8931$\\
$8192$ & $22$ & $0.8335$ & $0.4167$ & $0.7751$ & $0.9609$\\
$16384$ & $17$ & $0.9868$ & $0.4934$ & $0.9744$ & $0.9945$\\
$32768$ & $19$ & $0.9535$ & $0.4767$ & $0.9462$ & $0.9908$\\
$65536$ & $27$ & $0.8878$ & $0.4439$ & $0.8709$ & $0.9742$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The bottom-up recursion}
\label{subsec:bottomup-exp}
The script computes $S_J$ for $J\le262144$ with Theorem~\ref{thm:bottomup}, in $139.7$ seconds. The sets obtained coincide with those of Section~\ref{subsec:states-exp} for every $J\le3000$; the values of $N(J)$ coincide for $J\le65536$, and so does the membership of every initial state with $K\le65537$. For every $J\le262144$, $S_J$ is symmetric, $S_J$ has period $J/2$ when $J$ is even, $N(2k+1)=N(2k)$, and $4\mid N(J)$ when $J\ge4$. For the block $h=17$, the proportion of members among the $65536$ candidates is $56692/65536=0.8651$, and the mean of $N(K-1)/(K-1)$ over the block is $0.8652$. On the range $2^{16}\le J<2^{17}$, $N(J)/J$ takes values between $0.6683$, at $J=70695$, and $0.9996$, at $J=95306$, with mean $0.8652$. For the block $h=18$, the proportion of members among the $131072$ candidates is $92026/131072=0.7021$, and the mean of $N(K-1)/(K-1)$ over the block is $0.7028$. On the range $2^{17}\le J<2^{18}$, $N(J)/J$ takes values between $0.5114$, at $J=220351$, and $0.9414$, at $J=178820$, with mean $0.7028$. Table~\ref{tab:counting131} gives $A(x)$ for $70000\le x\le260000$; the value $A(65000)=56153$ coincides with Table~\ref{tab:counting65}. For $x=1000,2000,\dots,262000$, the ratio $A(x)/x$ takes values between $0.5132$, at $x=6000$, and $0.8750$, at $x=109000$.

\begin{table}[H]
\centering
\caption{The counting function $A(x)$ for $70000\le x\le260000$, obtained from the recursion of Theorem~\ref{thm:bottomup}.}
\label{tab:counting131}
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
$x$ & $A(x)$ & $A(x)/x$ & $x$ & $A(x)$ & $A(x)/x$ & $x$ & $A(x)$ & $A(x)/x$\\
\midrule
$70000$ & $60188$ & $0.8598$ & $135000$ & $116407$ & $0.8623$ & $200000$ & $165994$ & $0.8300$\\
$75000$ & $63912$ & $0.8522$ & $140000$ & $120170$ & $0.8584$ & $205000$ & $169363$ & $0.8262$\\
$80000$ & $68038$ & $0.8505$ & $145000$ & $123607$ & $0.8525$ & $210000$ & $172608$ & $0.8219$\\
$85000$ & $72221$ & $0.8497$ & $150000$ & $126717$ & $0.8448$ & $215000$ & $175779$ & $0.8176$\\
$90000$ & $76886$ & $0.8543$ & $155000$ & $129737$ & $0.8370$ & $220000$ & $178735$ & $0.8124$\\
$95000$ & $81814$ & $0.8612$ & $160000$ & $133227$ & $0.8327$ & $225000$ & $181754$ & $0.8078$\\
$100000$ & $86767$ & $0.8677$ & $165000$ & $137230$ & $0.8317$ & $230000$ & $185060$ & $0.8046$\\
$105000$ & $91604$ & $0.8724$ & $170000$ & $141392$ & $0.8317$ & $235000$ & $188478$ & $0.8020$\\
$110000$ & $96233$ & $0.8748$ & $175000$ & $145643$ & $0.8322$ & $240000$ & $191731$ & $0.7989$\\
$115000$ & $100429$ & $0.8733$ & $180000$ & $150193$ & $0.8344$ & $245000$ & $194655$ & $0.7945$\\
$120000$ & $104238$ & $0.8687$ & $185000$ & $154549$ & $0.8354$ & $250000$ & $197533$ & $0.7901$\\
$125000$ & $108240$ & $0.8659$ & $190000$ & $158583$ & $0.8346$ & $255000$ & $200792$ & $0.7874$\\
$130000$ & $112452$ & $0.8650$ & $195000$ & $162450$ & $0.8331$ & $260000$ & $204011$ & $0.7847$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The families of Theorem~\ref{thm:symfamilies}}
\label{subsec:symfam-exp}
The formula $c(2^{2^r}-1)=2^{2^r+r-1}$ holds for $0\le r\le12$. For $h\le300$, Theorem~\ref{thm:symfamilies}(2) gives $282$ pairs $(i,h)$ and Theorem~\ref{thm:symfamilies}(3) gives $222$ pairs $(i,h)$; for all of them $w$ is an even positive integer and $2^{h-1}+1<K<2^h$. Every exponent of parts (1) and (2) at most $262161=\beta(262145)-3$ is in $\mathcal{A}$, every exponent of part (3) in this range is not, according to the sets $S_J$ of Section~\ref{subsec:bottomup-exp}, and the big-integer greedy algorithm agrees for $a\le4000$. Table~\ref{tab:symfam} lists the exponents of parts (2) and (3) with $h\le18$.

\begin{table}[H]
\centering
\caption{The exponents $a=K+h-3$ of Theorem~\ref{thm:symfamilies}(2) (members) and~(3) (non-members) with $h\le18$, with $\sigma=2^{i-1}+1$.}
\label{tab:symfam}
\begin{tabular}{rrrrr@{\qquad}rrrrr}
\toprule
\multicolumn{5}{c}{Members, part (2)} & \multicolumn{5}{c}{Non-members, part (3)}\\
$i$ & $\sigma$ & $h$ & $K$ & $a$ & $i$ & $\sigma$ & $h$ & $K$ & $a$\\
\midrule
$1$ & $2$ & $4$ & $10$ & $11$ & $2$ & $3$ & $5$ & $19$ & $21$\\
$2$ & $3$ & $6$ & $35$ & $38$ & $2$ & $3$ & $8$ & $147$ & $152$\\
$1$ & $2$ & $7$ & $74$ & $78$ & $3$ & $5$ & $8$ & $133$ & $138$\\
$3$ & $5$ & $9$ & $261$ & $267$ & $2$ & $3$ & $11$ & $1171$ & $1179$\\
$1$ & $2$ & $10$ & $586$ & $593$ & $3$ & $5$ & $13$ & $4229$ & $4239$\\
$2$ & $3$ & $10$ & $547$ & $554$ & $4$ & $9$ & $13$ & $4105$ & $4115$\\
$1$ & $2$ & $13$ & $4682$ & $4692$ & $2$ & $3$ & $14$ & $9363$ & $9374$\\
$2$ & $3$ & $14$ & $8739$ & $8750$ & $2$ & $3$ & $17$ & $74899$ & $74913$\\
$4$ & $9$ & $14$ & $8201$ & $8212$ & $3$ & $5$ & $18$ & $135301$ & $135316$\\
$3$ & $5$ & $15$ & $16645$ & $16657$ & & & & &\\
$1$ & $2$ & $16$ & $37450$ & $37463$ & & & & &\\
$2$ & $3$ & $18$ & $139811$ & $139826$ & & & & &\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:allfam} gives the number of exponents up to $x$ produced by all the families of Theorems~\ref{thm:leading}, \ref{thm:members}, \ref{thm:nonmembers} and~\ref{thm:symfamilies}, with $H=\lfloor\log_2x\rfloor-1$, together with $(3+C_1)H$, $(\frac54+\frac E2+C_2)H$ and, for $x\le100000$, the exact values of $A(x)$ and $B(x)$. For every $x$ of the table, the member and non-member exponents are at most $x$ and disjoint, and for $x\le100000$ every member exponent is in $\mathcal{A}$ and every non-member exponent is not. For comparison, the script counts the exponents of the three families of Nicolas, in the notation of Proposition~\ref{prop:nicolascount}: for the six values $x=10^3,10^4,10^5,10^6,10^9,10^{12}$ of Table~\ref{tab:allfam}, $A_{\mathrm{N}}(x)=5,6,8,10,15,20$, where $\frac12\log_2x=4.98,6.64,8.30,9.97,14.95,19.93$, and $B_{\mathrm{N}}(x)=13,19,24,28,43,58$, where $\frac32\log_2x=14.95,19.93,24.91,29.90,44.85,59.79$; the corresponding numbers of Table~\ref{tab:allfam} are $22,37,49,61,100,139$ members and $17,25,35,42,69,97$ non-members. The script checks that the exponents $2^r+r-2$ have no candidate $K$, that the exponents $a+(2^a-10)/3$, $a\ge4$ even, have one, and that Algorithm~\ref{alg:membership} returns the answer of Nicolas on every exponent of the three families up to $10^6$.

\begin{table}[H]
\centering
\caption{Exponents up to $x$ produced by all the explicit families, compared with $(3+C_1)H$ and $(\frac54+\frac E2+C_2)H$ of Theorem~\ref{thm:counting2}, and with $A(x)$ and $B(x)$.}
\label{tab:allfam}
\begin{tabular}{rrrrrrrr}
\toprule
$x$ & $H$ & members & $(3+C_1)H$ & $A(x)$ & non-members & $(\frac54+\frac E2+C_2)H$ & $B(x)$\\
\midrule
$10^3$ & $8$ & $22$ & $31.72$ & $636$ & $17$ & $22.54$ & $365$\\
$10^4$ & $12$ & $37$ & $47.59$ & $5964$ & $25$ & $33.81$ & $4037$\\
$10^5$ & $15$ & $49$ & $59.48$ & $86767$ & $35$ & $42.27$ & $13234$\\
$10^6$ & $18$ & $61$ & $71.38$ & -- & $42$ & $50.72$ & --\\
$10^9$ & $28$ & $100$ & $111.04$ & -- & $69$ & $78.90$ & --\\
$10^{12}$ & $38$ & $139$ & $150.69$ & -- & $97$ & $107.08$ & --\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:explicit} gives the four explicit lower bounds of Theorems~\ref{thm:counting} and~\ref{thm:counting2}, with $H=\lfloor\log_2x\rfloor-1$, together with the numbers of family exponents with $h\le H$ on which they rest. For every $x$ of the table each number of family exponents is at least the corresponding bound, the exponents are at most $x$, and the member and non-member exponents are disjoint; for $x\le10^5$, Algorithm~\ref{alg:membership} confirms every family exponent used. For $x=10^5$ the explicit bounds of Theorem~\ref{thm:counting2} are $37.76$ and $21.55$, the families contain $49$ members and $35$ non-members, and $A(10^5)=86767$, $B(10^5)=13234$.

\begin{table}[H]
\centering
\caption{The explicit bounds $b_A=2H-\log_2H-3$ and $b_B=(\frac54+\frac E2)H-\log_2H-5$ of Theorem~\ref{thm:counting}, and $b'_A=(3+C_1)H-3\log_2H-10$ and $b'_B=(\frac54+\frac E2+C_2)H-3\log_2H-9$ of Theorem~\ref{thm:counting2}, with the numbers of member and non-member exponents of the families of Theorem~\ref{thm:counting} (columns 3 and 5) and of all the families (columns 7 and 9).}
\label{tab:explicit}
\begin{tabular}{rrrrrrrrrr}
\toprule
$x$ & $H$ & members & $b_A$ & non-members & $b_B$ & members & $b'_A$ & non-members & $b'_B$\\
\midrule
$16$ & $3$ & $4$ & $1.42$ & $5$ & $-0.42$ & $5$ & $-2.86$ & $5$ & $-5.30$\\
$64$ & $5$ & $8$ & $4.68$ & $8$ & $2.94$ & $12$ & $2.86$ & $9$ & $-1.88$\\
$256$ & $7$ & $11$ & $8.19$ & $12$ & $6.57$ & $19$ & $9.34$ & $13$ & $2.30$\\
$1000$ & $8$ & $13$ & $10.00$ & $14$ & $8.43$ & $22$ & $12.72$ & $17$ & $4.54$\\
$4096$ & $11$ & $19$ & $15.54$ & $20$ & $14.13$ & $34$ & $23.24$ & $24$ & $11.62$\\
$10000$ & $12$ & $21$ & $17.42$ & $21$ & $16.06$ & $37$ & $26.83$ & $25$ & $14.06$\\
$65536$ & $15$ & $26$ & $23.09$ & $28$ & $21.89$ & $49$ & $37.76$ & $35$ & $21.55$\\
$10^{5}$ & $15$ & $26$ & $23.09$ & $28$ & $21.89$ & $49$ & $37.76$ & $35$ & $21.55$\\
$10^{6}$ & $18$ & $33$ & $28.83$ & $33$ & $27.79$ & $61$ & $48.87$ & $42$ & $29.21$\\
$10^{9}$ & $28$ & $52$ & $48.19$ & $53$ & $47.69$ & $100$ & $86.61$ & $69$ & $55.48$\\
$10^{12}$ & $38$ & $73$ & $67.75$ & $74$ & $67.78$ & $139$ & $124.95$ & $97$ & $82.33$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Odd primes}
\label{subsec:primes-exp}
For $p=3,5,7,11$ the script checks Lemma~\ref{lem:cp}(3) for $n\le50000$ and Lemma~\ref{lem:cp}(1) for $pn\le200000$ against the definition of $c_p$, and Proposition~\ref{prop:Fp} for $n\le30$ by computing the product $(1-X)\cdots(1-X^n)$ in $\mathbb{F}_p[X]$ and dividing it by $1-X$ as long as possible. A brute-force search over $n\le200000$ decides the membership of the exponents $a\le13,8,7,5$ for $p=3,5,7,11$; the members found are $0,3,4,6,7,8,9,10,13$ for $p=3$ (with $c_3(n)=3^a$ for $n=1,13,27,215,513,1457,3645,9841,196829$), $0,5,6,8$ for $p=5$, $0,7$ for $p=7$ and $0$ for $p=11$. In these ranges the recursion of Theorem~\ref{thm:primestep} and the greedy algorithm applied to the big integers $p^{a+1}$ and $t_i$ agree with the search, and they agree with each other for $a\le1200$. The exponents $a\le20000$ without candidate are exactly those of Theorem~\ref{thm:primes}(3): $1,5,15,43,125,369,1099,3287,9849$ for $p=3$, $1,7,33,159,785,3911,19537$ for $p=5$, $1,9,59,403,2805,19613$ for $p=7$ and $1,13,135,1467,16109$ for $p=11$. The three parts of Theorem~\ref{thm:primefamilies} are confirmed; part (3) gives the exponents $2,22,186,1646,14770,132870$ for $p=3$, $3,80,1957$ for $p=5$, $4,202,9808$ for $p=7$ and $6,734,88582$ for $p=11$. Table~\ref{tab:primes} gives $A_p(x)$ for $x\le6000$ and the outcomes of the recursion for $a\le6000$.

\begin{table}[H]
\centering
\caption{The counting functions $A_p(x)$ for $p=3,5,7,11$, and the outcomes of the recursion of Theorem~\ref{thm:primestep} for $0\le a\le6000$: no candidate, immediate failure, a digit $d>p-1$, a remainder $w'>(p-1)i$, and success.}
\label{tab:primes}
\begin{tabular}{rrrrr}
\toprule
 & $p=3$ & $p=5$ & $p=7$ & $p=11$\\
\midrule
$A_p(500)$ & $381$ & $239$ & $212$ & $215$\\
$A_p(1000)$ & $733$ & $397$ & $556$ & $397$\\
$A_p(1500)$ & $1105$ & $616$ & $896$ & $577$\\
$A_p(2000)$ & $1442$ & $882$ & $1173$ & $804$\\
$A_p(2500)$ & $1893$ & $1252$ & $1485$ & $1100$\\
$A_p(3000)$ & $2317$ & $1676$ & $1812$ & $1334$\\
$A_p(3500)$ & $2675$ & $2063$ & $2074$ & $1524$\\
$A_p(4000)$ & $3082$ & $2413$ & $2348$ & $1718$\\
$A_p(4500)$ & $3483$ & $2753$ & $2606$ & $1955$\\
$A_p(5000)$ & $3879$ & $3012$ & $2858$ & $2221$\\
$A_p(5500)$ & $4277$ & $3300$ & $3127$ & $2449$\\
$A_p(6000)$ & $4664$ & $3611$ & $3406$ & $2677$\\
$A_p(6000)/6000$ & $0.7773$ & $0.6018$ & $0.5677$ & $0.4462$\\
\midrule
no candidate & $8$ & $6$ & $5$ & $4$\\
immediate failure & $4$ & $7$ & $8$ & $11$\\
digit $d>p-1$ & $675$ & $596$ & $343$ & $370$\\
remainder $w'>(p-1)i$ & $650$ & $1781$ & $2239$ & $2939$\\
success & $4664$ & $3611$ & $3406$ & $2677$\\
\bottomrule
\end{tabular}
\end{table}

For $p=3$ the $4$ immediate failures up to $6000$ are the exponents $2,22,186,1646$ of Theorem~\ref{thm:primefamilies}(3), as Theorem~\ref{thm:immediate} states. Grouping the candidates by $g$, the proportion of members is $0.6667$, $0.7778$, $0.7037$, $0.8395$, $0.6626$, $0.7586$, $0.7796$ for $g=2,\dots,8$ when $p=3$; $0.4000$, $0.6400$, $0.5200$, $0.3952$, $0.6474$ for $g=2,\dots,6$ when $p=5$; $0.2857$, $0.6735$, $0.4052$, $0.6318$ for $g=2,\dots,5$ when $p=7$; and $0.1818$, $0.6198$, $0.3681$ for $g=2,3,4$ when $p=11$.

\subsection{Immediate failures and the bottom-up recursion for odd primes}
\label{subsec:primes2-exp}
For $a\le100000$, the script determines the immediate failures from the first step of Theorem~\ref{thm:primestep} and compares them with the exponents given by the triples $(g,e,j)$ of Theorem~\ref{thm:immediate}. For $p=2$ there is none. For $p=3,5,7,11$ the two sets coincide; they are listed in Table~\ref{tab:immediate}. For $p=3$ they are the exponents of Theorem~\ref{thm:primefamilies}(3), and for every $p$ and $g$ their number is at most $(p-1)(p-2)$; the largest number for a single $g$ is $1,3,4,6$ for $p=3,5,7,11$.

\begin{table}[H]
\centering
\caption{The immediate failures $a\le100000$ (Theorem~\ref{thm:immediate}).}
\label{tab:immediate}
\begin{tabular}{rl}
\toprule
$p$ & immediate failures $a\le100000$\\
\midrule
$2$ & none\\
$3$ & $2,22,186,1646,14770$\\
$5$ & $2,3,41,54,80,1306,1957,24420,32558,48834$\\
$7$ & $2,4,20,82,102,202,3272,4906,6540,9808$\\
$11$ & $2,3,4,6,20,185,246,368,490,734,3224,19688,25312,29530,44293,59056,88582$\\
\bottomrule
\end{tabular}
\end{table}

The script computes the sets $S^{(p)}_K$ for $K\le20000$ with Theorem~\ref{thm:primebottomup}, in at most $13.8$ seconds for each prime. For every $K\le20000$ and $p=3,5,7,11$, $S^{(p)}_K$ is symmetric under $w\mapsto(p-1)K-w$, $N_p(K+1)=N_p(K)$ when $p\nmid K$, and $N_p(K+1)=p\,\#\{w\in S^{(p)}_K:\ p\mid w\}$ when $p\mid K$; the members obtained from these sets coincide with those of Theorem~\ref{thm:primestep} for $a\le1500$. Table~\ref{tab:primes10000} gives $A_p(x)$ for $x\le20000$. Table~\ref{tab:primegroups} groups the candidates $K$ by $g=g(K)$ and compares the proportion of members with the mean of $N_p(K)/((p-1)K+1)$, the proportion of successful states, over the same $K$. For every complete group with at least $2000$ candidates, namely $g=8,9$ for $p=3$, $g=6,7$ for $p=5$, $g=5,6$ for $p=7$ and $g=5$ for $p=11$, the two numbers differ by at most $0.0110$.

\begin{table}[H]
\centering
\caption{The counting functions $A_p(x)$ for $x\le20000$, obtained from Theorem~\ref{thm:primebottomup}.}
\label{tab:primes10000}
\begin{tabular}{rrrrrrrr}
\toprule
$x$ & $A_3(x)$ & $A_5(x)$ & $A_7(x)$ & $A_{11}(x)$ & $A_3(x)/x$ & $A_5(x)/x$ & $A_7(x)/x$\\
\midrule
$2000$ & $1442$ & $882$ & $1173$ & $804$ & $0.7210$ & $0.4410$ & $0.5865$\\
$4000$ & $3082$ & $2413$ & $2348$ & $1718$ & $0.7705$ & $0.6032$ & $0.5870$\\
$6000$ & $4664$ & $3611$ & $3406$ & $2677$ & $0.7773$ & $0.6018$ & $0.5677$\\
$8000$ & $5684$ & $4866$ & $4764$ & $3576$ & $0.7105$ & $0.6082$ & $0.5955$\\
$10000$ & $6518$ & $6097$ & $6244$ & $4433$ & $0.6518$ & $0.6097$ & $0.6244$\\
$12000$ & $7196$ & $7327$ & $7670$ & $5260$ & $0.5997$ & $0.6106$ & $0.6392$\\
$14000$ & $8166$ & $8712$ & $9035$ & $6162$ & $0.5833$ & $0.6223$ & $0.6454$\\
$16000$ & $9353$ & $10011$ & $10038$ & $7033$ & $0.5846$ & $0.6257$ & $0.6274$\\
$18000$ & $10490$ & $11328$ & $11015$ & $7916$ & $0.5828$ & $0.6293$ & $0.6119$\\
$20000$ & $11757$ & $12576$ & $11997$ & $8787$ & $0.5878$ & $0.6288$ & $0.5998$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering
\caption{Candidates $K$ grouped by $g=g(K)$: number of candidates, proportion of members, and mean of $N_p(K)/((p-1)K+1)$ over the group (complete groups only).}
\label{tab:primegroups}
\begin{tabular}{rrrrr@{\qquad}rrrrr}
\toprule
$p$ & $g$ & candidates & members & mean density & $p$ & $g$ & candidates & members & mean density\\
\midrule
$3$ & $5$ & $81$ & $0.8395$ & $0.7932$ & $5$ & $6$ & $3125$ & $0.6474$ & $0.6513$\\
$3$ & $6$ & $243$ & $0.6626$ & $0.6559$ & $5$ & $7$ & $15625$ & $0.6357$ & $0.6332$\\
$3$ & $7$ & $729$ & $0.7586$ & $0.7565$ & $7$ & $4$ & $343$ & $0.4052$ & $0.4243$\\
$3$ & $8$ & $2187$ & $0.7796$ & $0.7686$ & $7$ & $5$ & $2401$ & $0.6318$ & $0.6319$\\
$3$ & $9$ & $6561$ & $0.6033$ & $0.6005$ & $7$ & $6$ & $16807$ & $0.6018$ & $0.6085$\\
$5$ & $4$ & $125$ & $0.5200$ & $0.5304$ & $11$ & $4$ & $1331$ & $0.3681$ & $0.3926$\\
$5$ & $5$ & $625$ & $0.3952$ & $0.4173$ & $11$ & $5$ & $14641$ & $0.4446$ & $0.4405$\\
\bottomrule
\end{tabular}
\end{table}

For $x=1000,2000,\dots,20000$, the ratio $A_p(x)/x$ takes values between $0.5828$ and $0.7773$ for $p=3$, between $0.3970$ and $0.6293$ for $p=5$, between $0.5560$ and $0.6454$ for $p=7$, and between $0.3970$ and $0.4486$ for $p=11$.

For $a\le100000$ and $p=2,3,5,7,11$, the script determines the exponents with a candidate and $w_0=0$, and compares them with Proposition~\ref{prop:primezero}. For each of these primes, $w_0=0$ holds exactly when $u=p^g$, the exponents found are exactly the exponents $K+g-1$ with $K=(p^g-p)/(p-1)$, and the recursion of Theorem~\ref{thm:primestep} accepts each of them without any step. There are $16$ of them for $p=2$, namely $0,3,8,17,\dots,32780,65549$, the exponents of Theorem~\ref{thm:members}(1); $11$ for $p=3$, namely $0,4,14,42,124,368,1098,3286,9848,29532,88582$; $8$ for $p=5$, namely $0,6,32,158,784,3910,19536,97662$; $6$ for $p=7$, namely $0,8,58,402,2804,19612$; and $5$ for $p=11$, namely $0,12,134,1466,16108$. The equality $c_p(p^K)=p^{K+g-1}$ holds for every $K=(p^g-p)/(p-1)\le3000$, that is for $11,7,5,5,4$ values of $g$ when $p=2,3,5,7,11$.

\section{Conclusion}
\label{sec:conclusion}
The identity $c(n)=n+\frac12\sum_{i\in\mathcal{B}(n)}i2^i$ turns the question of Nicolas into the question of which powers of $2$ are sums of distinct terms of the superincreasing sequence $(j2^j)_{j\ge1}$ (Theorem~\ref{thm:equiv}). For every exponent there is at most one possible leading term, and the exponents without one are exactly $2^r+r-2$ (Theorem~\ref{thm:leading}); the remaining exponents are decided by a recursion on pairs of integers bounded by $a+3$ (Theorem~\ref{thm:step}, Corollary~\ref{cor:algo}). The closed formula $c(2^{K-2}+2^{K-s-2})=2^{K+h-3}$ and the failure criterion of Theorem~\ref{thm:step} give infinite explicit families of members and of non-members, which contain the families of Nicolas as the cases $s=1$ and $s=2$ (Theorems~\ref{thm:members} and~\ref{thm:nonmembers}) and are exactly the exponents decided by at most one iteration of the recursion (Theorem~\ref{thm:firststep}), and they give the bounds $A(x)\ge(2+o(1))\log_2x$ and $B(x)\ge(2.0533\ldots+o(1))\log_2x$ (Theorem~\ref{thm:counting}). The experiments of Section~\ref{sec:experiments} confirm these statements by three independent methods, reproduce the table of Nicolas, whose values are the numbers $A(x)-1$ of exponents $1\le a\le x$ in $\mathcal{A}$, and give $A(x)$ for $x\le65000$, with $A(x)/x$ between $0.5132$ and $0.8654$ for $x=1000,2000,\dots,65000$. The successful states satisfy the symmetry $w\mapsto J-1-w$, $N(2k+1)=N(2k)$ and $4\mid N(J)$ (Propositions~\ref{prop:symmetry} and~\ref{prop:Npairs}), and for $7\le h\le16$ the proportion of members among the candidates $K\in(2^{h-1},2^h]$ differs from the mean of $N(K-1)/(K-1)$ by at most $0.0171$. The states form a forest whose roots are the states $(J,0)$ and the failing states, with $v_2(J'+1+w')$ children at each state $(J',w')$ (Theorem~\ref{thm:forest}); exactly half of the successful states of each level lie in the tree of $(1,0)$ (Proposition~\ref{prop:roots}), and at the levels $2^m\le65536$ the ten largest trees contain between $89.31\%$ and $100\%$ of the states of the level. The sets $S_J$ also satisfy a recursion from the smallest elements of $T$ upwards, with period $J/2$ for even $J$ (Theorem~\ref{thm:bottomup}); with this recursion $A(x)$ is computed for $x\le262000$, and $A(x)/x$ lies between $0.5132$ and $0.8750$ for $x=1000,2000,\dots,262000$. The symmetry gives further explicit families and the bounds $A(x)\ge(3.9655\ldots+o(1))\log_2x$ and $B(x)\ge(2.8178\ldots+o(1))\log_2x$ (Theorems~\ref{thm:symfamilies} and~\ref{thm:counting2}). For every prime $p$, the function $c_p(n)=\sum_{k\le n}p^{v_p(k)}$, which counts the factor $1-X$ in $(1-X)\cdots(1-X^n)$ over $\mathbb{F}_p[X]$, admits the same reduction, a unique candidate and a recursion, and for odd $p$ there are infinitely many members and non-members (Theorems~\ref{thm:primes}, \ref{thm:primestep} and~\ref{thm:primefamilies}); the immediate failures, which do not occur for $p=2$, are described completely, and the bottom-up recursion and the symmetry extend to every prime (Theorems~\ref{thm:immediate} and~\ref{thm:primebottomup}). The asymptotic behaviour of $A(x)$ asked for in~\cite{nicolas2005open} is not determined by these results.

\subsection*{Declaration of interests}

The author declares no competing interests.

\subsection*{Funding sources}

This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\subsection*{Declaration of generative AI in scientific writing}

The author used Claude Opus 5.5 to assist in deriving the proofs, to write the experiment script \texttt{powers\_of\_two\_c.py}, and in preparing this manuscript; the author ran the experiments. After using this tool, the author reviewed and edited the content as needed and takes full responsibility for the content of the publication.

\subsection*{Data availability}

The experiments of Section~\ref{sec:experiments} are reproduced by running the script \texttt{powers\_of\_two\_c.py} with the options \texttt{--xmax 20000 --jmax2 262144 --pxmax 6000 --primes 3,5,7,11 --kmax 20000}, using Python~3.12.3 and NumPy~2.4.6.


\bibliographystyle{elsarticle-num}
\bibliography{biblio}

@article{nicolas2005open,
  title     = {Some open questions},
  author    = {Nicolas, Jean-Louis},
  journal   = {The Ramanujan Journal},
  volume    = {9},
  pages     = {251--264},
  year      = {2005},
  publisher = {Springer},
  doi       = {10.1007/s11139-005-0836-2}
}

@article{bretechepomerancetenenbaum2005,
  title     = {Products of ratios of consecutive integers},
  author    = {de la Bret{\`e}che, R{\'e}gis and Pomerance, Carl and Tenenbaum, G{\'e}rald},
  journal   = {The Ramanujan Journal},
  volume    = {9},
  pages     = {131--138},
  year      = {2005},
  publisher = {Springer},
  doi       = {10.1007/s11139-005-0831-7}
}

@article{hwangjansontsai2024,
  title     = {Identities and periodic oscillations of divide-and-conquer recurrences splitting at half},
  author    = {Hwang, Hsien-Kuei and Janson, Svante and Tsai, Tsung-Hsi},
  journal   = {Advances in Applied Mathematics},
  volume    = {155},
  pages     = {102653},
  year      = {2024},
  publisher = {Elsevier},
  note      = {Full version: arXiv:2210.10968},
  doi       = {10.1016/j.aam.2023.102653}
}

@book{sloaneplouffe1995,
  title     = {The Encyclopedia of Integer Sequences},
  author    = {Sloane, N. J. A. and Plouffe, Simon},
  publisher = {Academic Press},
  address   = {San Diego},
  year      = {1995},
  isbn      = {0-12-558630-2}
}

@misc{oeisA006520,
  author       = {{OEIS Foundation Inc.}},
  title        = {Entry {A006520}, Partial sums of {A006519}, in {The On-Line Encyclopedia of Integer Sequences}},
  year         = {2026},
  howpublished = {\url{https://oeis.org/A006520}},
  note         = {Accessed on 10 November 2026}
}

@article{alloucheshallit1992,
  title     = {The ring of $k$-regular sequences},
  author    = {Allouche, Jean-Paul and Shallit, Jeffrey},
  journal   = {Theoretical Computer Science},
  volume    = {98},
  number    = {2},
  pages     = {163--197},
  year      = {1992},
  publisher = {Elsevier},
  doi       = {10.1016/0304-3975(92)90001-V}
}

@article{merklehellman1978,
  title     = {Hiding information and signatures in trapdoor knapsacks},
  author    = {Merkle, Ralph C. and Hellman, Martin E.},
  journal   = {IEEE Transactions on Information Theory},
  volume    = {24},
  number    = {5},
  pages     = {525--530},
  year      = {1978},
  publisher = {IEEE},
  doi       = {10.1109/TIT.1978.1055927}
}

@article{dixmiernicolas2002,
  title   = {Parit{\'e} de certains nombres de partitions},
  author  = {Dixmier, Jacques and Nicolas, Jean-Louis},
  journal = {Travaux Math{\'e}matiques, Publication du Centre Universitaire de Luxembourg},
  volume  = {13},
  pages   = {93--153},
  year    = {2002}
}

@article{flajoletetal1994,
  title   = {Mellin transforms and asymptotics: digital sums},
  author  = {Flajolet, Philippe and Grabner, Peter and Kirschenhofer, Peter and Prodinger, Helmut and Tichy, Robert F.},
  journal = {Theoretical Computer Science},
  volume  = {123},
  number  = {2},
  pages   = {291--314},
  year    = {1994}
}


\end{document}